\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,amssymb,amsthm,enumitem,booktabs}
\usepackage[letterpaper,textwidth=6.20in,textheight=9.10in,centering]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,patterns,decorations.pathreplacing,fit}
\definecolor{ink}{HTML}{173754}
\definecolor{teal}{HTML}{006B65}
\usepackage[colorlinks,linkcolor=ink,citecolor=teal,urlcolor=teal,bookmarksnumbered=true]{hyperref}
\setlist{itemsep=2pt,parsep=0pt,topsep=4pt,leftmargin=*}
\newtheorem*{diamcor}{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{claim}[theorem]{Claim}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\bw}{bw}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\dist}{dist}
\newcommand{\eps}{\varepsilon}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[1]
\hypersetup{pdfauthor={Mingchang Liu},pdftitle={Trees with many leaves in the Loebl-Komlos-Sos conjecture}}
\title[Trees with many leaves]{Trees with many leaves in the Loebl--Koml\'os--S\'os conjecture}
\author{Mingchang Liu}
\date{}
\begin{document}
\begin{abstract}
Let $G$ be a nonempty graph in which at least half the vertices have degree at least $k$.
We prove that $G$ contains every $k$-edge tree with at least
$(k-2-\epsilon\sqrt{k})/2$ leaves, for some absolute $\epsilon>0$ and all sufficiently large $k$.
For every $k$ it suffices that the leaf count be at least the size of the smaller colour class minus two.
This includes all trees of diameter at most six.
The proof uses a separate embedding theorem for trees in which
deleting the tips and midpoints of pendant two-edge paths leaves
at most $10^{-5}k$ vertices. These paths may share a parent.
\end{abstract}
\maketitle
\section{Introduction}
A leaf is easy to add to a partially embedded tree if its parent has
many neighbours. The Loebl--Koml\'os--S\'os conjecture supplies such
vertices in abundance, but gives no control over how they are joined.
Call a nonempty graph a \emph{median host} for $k$ if at least half
its vertices have degree at least $k$. The conjecture asserts that every
such host contains every tree with $k$ edges \cite[Conjecture~3.3]{Stein}.
For the strict-majority version see \cite[Conjecture~2.3]{EFLS}.
Graphs are finite and simple. Nonempty means having at least one vertex. Copies need not be induced.

Write $\ell(T)$ for the number of leaves of $T$. The following bound is
independent of the order of the host.

\begin{theorem}\label{thm:leaf}
There are absolute constants $\epsilon>0$ and $k_0$ such that for
$k\ge k_0$ every median host for $k$ contains every $k$-edge tree $T$ with
\[
                    \ell(T)\ge (k-2-\epsilon\sqrt{k})/2.
\]
\end{theorem}

The proof uses the companion paper \cite{BW} only in Section~\ref{sec:low}. The next two theorems
do not depend on that paper. Neither appendix is needed for the
three main results.

Why one half? Take a colour class $C$ and try to place its $u$
nonleaves at high vertices. The leaves attached to them can then
wait until the end. We show that $u-2$ such leaves suffice. Adding
the leaves in $C$ to both counts gives $\ell(T)\ge |C|-2$, a condition
easiest to meet for the smaller class.

\begin{theorem}\label{thm:colour}
Let $T$ be a tree with $k\ge1$ edges whose smaller colour class has
size $a$. If $\ell(T)\ge a-2$, then every median host for $k$ contains $T$.
\end{theorem}

For a different use of the smaller class, the skew conjecture
\cite[Conjecture~1]{KPR} asks whether the proportion of high vertices
can be lowered to $a/(k+1)$.
Here we keep the proportion at one half.

In particular $\ell(T)\ge\lfloor(k+1)/2\rfloor-2$ suffices.
The larger class contains at least $2(k+1-a)-k=k+2-2a$ leaves by
summing its degrees. Thus $3a\le k+4$ also suffices. Heissan and
Tiner \cite[Theorem~1]{HT} proved the result for $a\le k/6+1$.

\begin{diamcor}
Every median host for $k$ contains every $k$-edge tree of diameter
at most six.
\end{diamcor}
\begin{proof}
Root the tree at a centre. Each vertex at distance two is a leaf
or has a leaf child. The colour class containing the centre therefore
has size at most $\ell(T)+1$. Apply Theorem~\ref{thm:colour}.
\end{proof}

Piguet and Stein \cite[Theorem~2]{PS} proved the conjecture for
diameter at most five. The vertex formulation of Erd\H{o}s problem~580
\cite[Conjecture~2.1]{EFLS} asks for trees on at most $\lfloor n/2\rfloor$
vertices at degree threshold $\lceil n/2\rceil$. Zhao \cite{Zhao}
proved the stronger bound of $\lfloor n/2\rfloor$ edges for large $n$.
For the vertex formulation, \cite{Amigo} treats several families
for every $n$, including diameter-six
caterpillars and trees with $3I\le |T|+9$, where $I$ counts nonleaves.

\subsection{Two counts of leaves}
Assume $k\ge2$ and let $N$ be the tree induced by the nonleaves of $T$.
Call $N$ the \emph{core} and its leaves \emph{terminals}.
When $|N|>2$, a terminal carrying just one original leaf is the
\emph{midpoint} of a \emph{pure arm}. This two-edge path runs from
the terminal's neighbour in $N$ (the \emph{parent}) to the leaf
(the \emph{tip}). Arms may share a parent. Selecting $P$ arms and
deleting their midpoints and tips leaves $S=k+1-2P$ vertices. See Figure~\ref{fig:arms}.

\begin{theorem}\label{thm:arm}
Let $T$ be a tree with $k\ge5$ edges. If $T$ has $P$ pure arms
with $k+1-2P\le10^{-5}k$, then every median host for $k$ contains $T$.
\end{theorem}
The arms may be distributed arbitrarily among the parents. For instance
one can attach two-edge paths to the vertices of an arbitrary tree. As
soon as their number is large enough compared with its order, the
result applies.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 core/.style={circle,fill=ink,inner sep=2pt},
 leaf/.style={circle,fill=white,draw=ink,thick,inner sep=1.65pt}]
\foreach \x in {0,7}{
 \begin{scope}[xshift=\x cm]
 \draw[ink,thick] (0,0)--(3.6,0);
 \foreach \i in {0,1.2,2.4,3.6} \node[core] at (\i,0){};
 \foreach \i/\j in {1.2/1,2.4/-1,3.6/1,3.6/-1}{
  \draw[ink] (\i,0)--++(0,.66*\j) node[leaf]{};
 }
 \end{scope}}
\foreach \i/\j in {0/-1,0/1,2.4/1}{
 \draw[teal,very thick] (\i,0)--++(-.48,.59*\j)
 node[core,fill=teal]{}--++(-.48,.59*\j) node[leaf,draw=teal]{};
}
\node[core,label=below right:{\scriptsize parent}] at (0,0){};
\node[core] at (2.4,0){};
\node[left=2pt] at (-.48,.59) {\scriptsize midpoint};
\node[left=2pt] at (-.96,1.18) {\scriptsize tip};
\draw[ink,->,thick] (4.18,0)--(6.3,0) node[midway,above]{remove};
\node at (5.24,-.32){$2P$ vertices};
\end{tikzpicture}
\caption{Three pure arms at two parents. Here $k=13$ and $\ell(T)=7$.
Solid vertices belong to the original core. Removing the three
midpoints and their tips leaves $S=8$ vertices. The leftmost retained vertex is now a leaf
but does not count towards $\ell(T)$.}
\label{fig:arms}
\end{figure}

A count of original leaves alone gives no such description. Start
with a path on $4m$ vertices, $m\ge3$, and attach one leaf to
every vertex except six internal vertices, three of each colour.
Then $k=8m-7$ and $\ell(T)=4m-6=a-3$, just outside
Theorem~\ref{thm:colour}. Only the two ends of the path give pure arms.
It is the assumption that a median host \emph{misses} the tree
that will force almost all vertices into these arms.

We first prove Theorem~\ref{thm:colour} by counting orderings of the
host vertices (Sections~\ref{sec:orders} and~\ref{sec:equality}).
Sections~\ref{sec:flow} and~\ref{sec:cross} prove Theorem~\ref{thm:arm}
by allocating neighbours simultaneously at all the parents.
Appendices~\ref{sec:dominant} and~\ref{sec:deviation} give variants
with extra information on the distribution of the arms or of the
host degrees.

For Theorem~\ref{thm:leaf}, put $E=k-2\ell(T)-2$. We will rule out a
sequence of counterexamples with $1\le E=o(\sqrt k)$. If the core has
few terminals, we apply the positive-leaf result of \cite{BW} to the
tree or the decomposition of \cite{BW} to its core
(Section~\ref{sec:low}). Otherwise we return to the
ordering argument. Counting where its inequalities are nearly tight
forces linearly many pure arms. Their parents number only $O(E)$,
and the diameter of the core is also $O(E)$
(Sections~\ref{sec:high}--\ref{sec:diam}). Multiplying these bounds
will give $S=O(E^2)$, which explains the square root.

\subsection{Notation and reductions}
A single edge and stars are immediate, so we assume $I=|N|\ge2$.
For a vertex $v$ of $N$ write $\ell_v$ for the number of original
leaves at $v$, its \emph{load}. Put $\ell=\ell(T)$. For each colour
$C\in\{A,B\}$ write $I_C=|C\cap V(N)|$ and $M_C=\sum_{v\in C\cap V(N)}\ell_v$.
Thus $M_C$ counts leaves by the colour of their \emph{parent}.
The deficit of colour $C$ is
\[
 \eta_C=I_C-2-M_C=|C|-\ell-2,\qquad
 E=1+\eta_A+\eta_B,\qquad 2I=k+4+E .
\]
Write $X_C$ for the sum of $(\ell_v-1)_+$ on that colour of the core,
where $z_+=\max\{z,0\}$, and put $X=X_A+X_B$. Then
$Z_C=2+\eta_C+X_C$ vertices of that colour in $N$ have load zero.
We call them \emph{zeros}.
The two thresholds
\[
 \tau=|A|-1=I_A-1+M_B=I-3-\eta_B,\qquad
 \rho=|B|-1=I_B-1+M_A=I-3-\eta_A
\]
sum to $k-1$.

In the host $G$, write $H$ for the high vertices, those of degree at
least $k$, and $O$ for the ordinary vertices, with $h=|H|\ge o=|O|$.
Write $N_L(x)=N_G(x)\cap L$, $N_L[x]=N_L(x)\cup\{x\}$,
$d_L(x)=|N_L(x)|$ and $e(L)=e(G[L])$. For disjoint $L,M$, let
$G[L,M]$ consist of the edges between the sets and write $e(L,M)$
for their number. For a fixed tree $T$, a \emph{minimal host}
is a median host missing $T$ of least order, breaking ties by fewest edges.
Then $O$ is independent and every high vertex adjacent to $O$ has
degree exactly $k$, by deleting an edge. Deleting a nonempty set
$D\subseteq O$ loses at most $|N_H(D)|$ high vertices, so minimality gives
\[
                        |D|<2|N_H(D)|.
\]

In a sequence of such hosts with $k\to\infty$ we have $h>3k$
eventually. Indeed, otherwise $k+1\le |G|\le6k$ along a subsequence,
contrary to the dense theorem of Hladk\'y and Piguet
\cite[Theorem~1.5]{HP} with $q=1/7$, also proved independently by
Cooley \cite{Cooley}. For trees with a positive proportion of leaves,
Pokrovskiy \cite[\S6, after Problem~6.11]{Pok} announces joint work with Versteegen and
Williams under a bounded-degree assumption. Here the maximum degree is
unrestricted.

For general trees, Hladk\'y et al.\ \cite[Theorem~1.2]{HKPS}
prove an approximation with degree $(1+\alpha)(k+1)$ and proportion
$1/2+\alpha$ for any fixed $\alpha>0$ and large $k$.
F\"uredi and Simonovits \cite[Theorem~6.7]{FS} record an announcement
of the full large-$k$ result. The overview
\cite[\S5]{HPS} describes the proof as work in progress.
Our proofs do not rely on these announcements.

An online argument \cite{Davis} gives containment when the core
is not a star, has a vertex of load zero and the graph induced by $H$
has average degree at least $I-2$. Our proof of the equality case in
Theorem~\ref{thm:colour} works directly with orders of all the vertices
and keeps the two colours separate.
\section{Permitted embeddings and degree bounds}\label{sec:orders}

A leaf can wait if its parent goes to a high vertex. At an ordinary
vertex we may have to place the leaf immediately. We therefore let
the image of a parent determine which children are required.
Our counting argument builds on GPT-6 Astra's permutation proof
of the Erd\H{o}s--S\'os conjecture \cite{Astra} and its reformulation
by Riordan and Scott \cite{RS}, who credit Bloom's exposition \cite{Bloom}.

\subsection{Counting neighbours in an order}

Let \(G\) be any nonempty graph of order \(n\). Fix sets
\(U,W\subseteq V(G)\) for the two colours \(A,B\) of a rooted tree.
For a tree vertex \(v\), let \(S_v\) be its allowed set and \(S_v^*\)
the set for the other colour. For each parent--child edge \(vs\)
specify a set \(R_{vs}\subseteq S_v\) of images of \(v\) at which
\(s\) is mandatory.

Root each subtree \(F\) at its vertex \(u\) nearest the original root.
A \emph{permitted copy} of \(F\) embeds a connected subtree of \(F\)
containing \(u\), mapping each included \(v\) into \(S_v\). It must
include each child \(s\) in \(F\) for which the image of \(v\) belongs
to \(R_{vs}\). Only edges of \(F\) enter these rules. The map is
injective on all included vertices, including across the colours.
Put
\[
 C_F=\sum_{vs\in E(F)} |R_{vs}|,\qquad
 D=\bigl|\{(x,y)\in U\times W\mid xy\in E(G)\}\bigr|,
\]
with the parent written first in the sum.

In a permutation \(\pi\) of \(V(G)\) starting at \(x\in S_u\), call
the neighbours of \(x\) in \(S_u^*\) eligible and denote their number
by \(d^*(x)\). The sum of \(d^*(x)\) over allowed first vertices is
\(D\) for either root colour, by reversing ordered edges. We normalise
counts by summing over all such permutations and dividing by
\((n-1)!\). Equivalently, we take the expectation over a uniform tail
for each \(x\), then sum over \(x\).

Let \(b_F(\pi)\) count eligible neighbours up to and including the end
of the shortest prefix admitting a permitted copy of \(F\) rooted at
\(x\). A copy may use the vertices of the prefix in any order.
If there is no such prefix, put \(b_F(\pi)=d^*(x)+1\). Write \(B_F\)
for the normalised sum of \(b_F\).

We adapt the permissions, shortest prefix, rotation and tail reversal
of Liu and Ning \cite[Lemma~3.1]{LN}. Here we count only eligible
neighbours and allow \(U,W\) to overlap, even when one contains the other.

\begin{lemma}\label{lem:order}
We have \(B_F\le C_F\). Consequently \(D+|S_u|>C_F\) guarantees a
permitted copy of \(F\).
\end{lemma}
\begin{proof}
For a singleton both counts vanish. Otherwise cut an edge \(us\) at
the root, leaving pieces \(P,Q\) rooted at \(u,s\), respectively.
For an order \(\pi\) starting at \(x\in S_u\), let \(Y(\pi)\) consist
of the eligible neighbours \(y\) for which the suffix starting at
\(y\) admits no permitted copy of \(Q\) rooted at \(y\).

The normalised sum of \(|Y(\pi)|\) is at most \(B_Q\).
Indeed, for each such \(y\) rotate
\[
 (x,L,y,L')\ \longmapsto\ (y,L',x,L).
\]
Now \(x\) is eligible from \(y\), and the prefix strictly before \(x\)
fails to supply \(Q\). Hence the mark at \(x\) is counted by \(b_Q\)
in the rotated order. The order and this mark recover the original
order and \(y\). This uses only permutations of \(V(G)\), so a vertex
of \(U\cap W\) still occupies a single position.

Reverse the tail after the shortest prefix witnessing \(P\) at \(x\),
leaving the order unchanged if no witness exists. This is an involution,
since the prefix and all its shorter prefixes are unchanged. In the
resulting order \(\pi'\),
\[
 b_F(\pi')\le b_P(\pi)+|Y(\pi)|+\mathbf 1_{\{x\in R_{us}\}} .
\]
Indeed \(b_P(\pi)\) alone suffices if no witness exists or \(s\)
is optional. Otherwise take the last eligible neighbour outside
\(Y(\pi)\) in the old tail. Its witnessing suffix for \(Q\) now lies
entirely after the prefix for \(P\) and ends at this neighbour. All
eligible neighbours earlier in the reversed tail belong to \(Y(\pi)\).
If there is no such choice, the right side is at least \(d^*(x)+1\).

Summing gives \(B_F\le B_P+B_Q+|R_{us}|\), proving the first assertion
by induction. In the absence of a permitted copy, \(B_F=D+|S_u|\).
\end{proof}

\subsection{Jumps and spans}

We need to add the excesses of many identical branches, even when
they share a parent. The two operations of Riordan and Scott
\cite[Theorem~7]{RS} let us count the choices left over in each branch.
An eligible neighbour \(y\) is a \emph{jump}
for \(F\) if the prefix strictly before \(y\) admits a permitted copy
of \(F\) at the first vertex \(x\). Let \(J_F\) be the normalised
number of jumps and put
\[
 \Delta(F)=J_F-D+C_F .
\]
For a \emph{span} for \(F\), start instead at \(x\in S_u^*\) and mark
a neighbour \(y\in S_u\) if the prefix through \(y\), with \(x\)
excluded, admits a permitted copy of \(F\) rooted at \(y\).

\begin{lemma}\label{lem:jump}
The normalised number of spans for \(F\) is \(J_F\), and
\(\Delta(F)\ge C_F-B_F\ge0\).
If \(P\) is obtained by adding a new root with sole child the root
of \(F\), then \(\Delta(P)\ge\Delta(F)\). The difference is at least
the normalised number of jumps for \(P\) that are not spans for \(F\).
If two pieces \(F_1,F_2\) meet only at their common root, then
\[
 \Delta(F_1\cup F_2)\ge\Delta(F_1)+\Delta(F_2).
\]
\end{lemma}
\begin{proof}
Swapping the first and marked vertices sends a jump for \(F\) in
\((y,L,x,L')\) to a span for \(F\) in \((x,L,y,L')\) and conversely.
The witness uses precisely the same available set \(\{y\}\cup L\).
The jump count in an order is \(d^*(x)-b_F(\pi)\) when a prefix
succeeds and zero otherwise. Thus \(J_F\ge D-B_F\), and
Lemma~\ref{lem:order} gives the first bound.

For a new root \(v\) with child \(u\), if \(x\in R_{vu}\), the first
span for \(F\) supplies a copy of \(P\) through that mark. Every
later span is therefore a jump for \(P\). If \(x\notin R_{vu}\),
every eligible neighbour is a jump. Thus at most \(|R_{vu}|\)
spans in the normalised count fail to jump. Since
\(C_P-C_F=|R_{vu}|\), the asserted difference follows.

For the union, fix \(x\) and intersect the jumps for \(F_1\) in the
given order with those for \(F_2\) after reversing the entire tail.
The intersection has size at least the sum of the two counts minus
\(d^*(x)\). To make every common mark a jump for the union, take the
shortest suffix of the original tail which together with \(x\) admits
\(F_2\) at \(x\). Reverse this suffix and move it to the front of the
tail, preserving the rest in order. Use the empty suffix if \(x\)
suffices and the whole tail if no copy exists. This is a bijection.
The inverse reverses the shortest witnessing prefix of the new tail
and moves it to the end, with the same conventions. A shorter witness
in either direction would contradict minimality in the other.

For a common mark the chosen suffix lies strictly after it in the old
order. Thus its witness is disjoint outside \(x\) from the earlier
\(F_1\) witness. Both now precede the mark and together satisfy all
the rules at \(x\). Summing gives
\(J_{F_1\cup F_2}\ge J_{F_1}+J_{F_2}-D\), and the costs add.
\end{proof}

In particular, a branch consisting of a parent, one child and all
descendants of that child can be counted in full. For any edge-disjoint
collection of such branches, \(\Delta(T)\) is at least the sum of
their excesses. Split at the root into its child branches. Count
each selected branch there, and on each other branch use the
single-child bound and recurse. This allows several selected branches
at the same parent.

\subsection{The two degree thresholds}

Return to a median host omitting \(T\), with \(O\) independent and
\(I\ge2\). Root \(T\) at any vertex of \(N\). Require every nonleaf
child, and make each original leaf mandatory exactly when its parent
has an ordinary image. A permitted copy contains the entire core.
Its omitted leaves can be appended at high vertices in \(G\), since
at each step at most \(k-1\) neighbours of the parent are occupied.
Consequently there is no permitted copy for \emph{any} \(U,W\).

Write \(R_H=\sum_{x\in H}(d_G(x)-k)\), and recall that
\(\tau=I_A-1+M_B\) and \(\rho=I_B-1+M_A\).

\begin{lemma}\label{lem:profile}
For either naming of the colours,
\begin{equation}\label{eq:orders-profile}
 R_H+\tau(h-o)+
 \sum_{y\in O}\bigl((\tau-d_H(y))_++(d_H(y)-\rho)_+\bigr)
 \le \eta_A h .
\end{equation}
In particular both deficits are nonnegative. With \(U=H\),
\(W=V(G)\) and root \(u\in V(N)\),
\begin{equation}\label{eq:orders-excess}
 \Delta(T)=C_T-D=|S_u|+\eta_A h-\tau(h-o)-R_H .
\end{equation}
Thus \(\Delta(T)\le(\eta_A+1)h\le Eh\) if \(u\) has colour \(A\).

We also have the uniform degree bounds
\begin{align}
 R_H+k(h-o)+\sum_{y\in O}|d_H(y)-k/2|&=O(Eh), \label{eq:orders-dev}\\
 (\ell+1)h\le e(H,O)&\le (I-3)h, \label{eq:orders-cross}\\
 (I-1-E)h\le 2e(H),\qquad 2e(L)&\le(I-2)|L|\quad(L\subseteq H).
 \label{eq:orders-high}
\end{align}
\end{lemma}
\begin{proof}
Counting mandatory edges by the colour of the child gives
\[
 C_T-|S_u|=(I_B-1)|U|+(I_A-1)|W|
            +M_A|U\cap O|+M_B|W\cap O| .
\]
Indeed the nonleaf children account for all core vertices except the
root, which explains why subtracting \(|S_u|\) removes the dependence
on its colour. By Lemma~\ref{lem:order} this expression is at least
\(D\). At \(U=H,\ W=V(G)\) we have \(D=kh+R_H\), so
\[
 C_T-|S_u|-D=\eta_A h-\tau(h-o)-R_H .
\]
There are no jumps for \(T\), proving \eqref{eq:orders-excess}.

Removing \(y\in O\) from \(W\) decreases \(C_T-|S_u|-D\) by
\(\tau-d_H(y)\). Adding \(y\) to \(U\) decreases it by
\(d_H(y)-\rho\). Since \(O\) is independent, these changes add,
even if a vertex changes membership in both sets. Make every change
giving a positive decrease. The result is still nonnegative, giving
\eqref{eq:orders-profile}. Since \(\tau\ge0\) and \(h\ge o\), this
forces \(\eta_A\ge0\), and exchanging the colours gives \(\eta_B\ge0\).

Summing the two positive parts separately yields
\[
 \tau h-\eta_A h\le e(H,O)\le \rho o+\eta_A h\le(\rho+\eta_A)h .
\]
Here \(\tau-\eta_A=\ell+1\) and \(\rho+\eta_A=I-3\), proving
\eqref{eq:orders-cross}. Subtracting the upper bound from \(kh+R_H\)
gives the lower bound in \eqref{eq:orders-high}. For the upper bound
(see also \cite[\S2]{DavisProof}),
use Lemma~\ref{lem:order} on \(N\) with both allowed sets equal to
\(L\) and every child mandatory. A copy would extend to \(T\), so
\(2e(L)+|L|\le(I-1)|L|\).

Finally, \(\tau+\rho=k-1\) and \(\tau-\rho=\eta_A-\eta_B\), so
both thresholds are within \(E/2\) of \(k/2\). For each \(y\) the
two positive parts in \eqref{eq:orders-profile} plus \(E/2\) bound
\(|d_H(y)-k/2|\). Also \(k(h-o)\le 2\tau(h-o)+Eh\). These give
\eqref{eq:orders-dev}.
\end{proof}
\section{Equality in the colour bound}\label{sec:equality}

\begin{proof}[Proof of Theorem~\ref{thm:colour}]
Suppose that a median host misses \(T\), and take a minimal such host.
Choose \(A\) to be a smaller colour class of \(T\). Since
\(a=I_A+M_B\), our hypothesis gives
\[
  \eta_A=a-2-\ell\le 0.
\]
Lemma~\ref{lem:profile} forces equality. In particular \(I_A=M_A+2\),
so \(\tau=I_A-1+M_B>0\). The same lemma gives
\[
  h=o,\qquad d_H(y)\le\rho=I-3\quad(y\in O).
\]
To force one more neighbour at an ordinary vertex, we adapt the
extremal argument of Riordan and Scott \cite[\S4, proof of Theorem~2,
steps (1)--(2)]{RS}. Cutting off a branch will force every order
to attain its upper bound on spans. Here that bound depends on
whether the first vertex is high or ordinary.

Every terminal has at least one original leaf, so at most \(M_A<I_A\)
vertices of \(A\) in \(N\) are terminals. From a nonterminal in
\(A\cap V(N)\) choose a most
distant vertex \(w\) of colour \(B\) in \(N\). Apart from its neighbour
\(u\) towards the starting vertex, all neighbours of \(w\) in \(N\)
are terminals, since a further step would reach a more distant vertex
of colour \(B\). Let \(r\) count these terminals and put \(t=\ell_w\).
We allow \(r=0\), in which case \(t\ge1\).

Root \(T\) at \(u\), allowing \(H\) for \(A\) and \(V(G)\) for \(B\).
Require every nonleaf child and require original leaves precisely at
ordinary parents. In the notation of Section~\ref{sec:orders}, we have
\(C_T=D+h\) by equality in the profile bound. Cut the edge \(uw\)
and retain the component \(F\) of \(u\), keeping the original rules.
The edge \(uw\) costs \(h\), the \(r\) edges to terminals cost \(2rh\),
and the leaves at \(w\) cost \(th\). The leaves of the terminals cost
nothing. Hence Lemma~\ref{lem:jump} gives
\[
  J_F\ge D-C_F=(2r+t)h.
\]

By the swap in Lemma~\ref{lem:jump}, \(J_F\) also counts, with the same
normalisation, the following marks in orders starting at \(y\in V(G)\).
Mark a high neighbour \(x\) of \(y\) if the prefix through \(x\), excluding
\(y\), contains a permitted copy of \(F\) rooted at \(x\).
There are at most \(r\) marks if \(y\in H\) and at most \(r+t\) if
\(y\in O\). Indeed, with one more mark, use the copy at the first
mark, put \(w\) at \(y\), and use later marks for its \(r\) terminal
neighbours and, if \(y\) is ordinary, its \(t\) leaves. All remaining
leaves have high parents and can be added greedily.

These upper bounds sum after normalisation to \(rh+(r+t)o=(2r+t)h\).
Thus every order attains its bound. Fix \(y\in O\) and place all its
neighbours immediately after it. There are \(r+t\ge1\) marks.
The first copy contains the \(I-r-1\) vertices of the core remaining
in \(F\), all inside \(N_H(y)\). The later marks give distinct further
neighbours, so
\[
  d_H(y)\ge (I-r-1)+(r+t-1)=I+t-2>I-3,
\]
a contradiction.
\end{proof}
\section{Placing the arms and bounding exceptional degrees}\label{sec:flow}

We turn to Theorem~\ref{thm:arm}. Fix a minimal host missing \(T\).
We first allow \(k\ge5\) and \(S\le10^{-4}k\), so that the placement
lemma also applies in Appendix~\ref{sec:dominant}. Each selected arm
has a parent, a midpoint and a tip. The \emph{quota} of a vertex is
the number of selected arms for which it is the parent. Write \(P_C\)
for the sum of the quotas in colour \(C\), naming the colours so that
\(m=P_A\ge P/2\).

Deleting the selected midpoints from \(N\) leaves a nonempty tree \(J\)
containing every parent. Indeed, \(I\le2\) would give \(P\le2\), contrary
to the bound on \(S\), and in a larger tree two terminals cannot be
adjacent. Thus \(1\le |J|=I-P\le S\). In particular
\[
  P=(k+1-S)/2\le k/2,\qquad m\ge k/5,\qquad P_B\le k/4,
  \qquad |I-k/2|\le S.
\]

\subsection{Three placements}
Once we specify which vertices of \(J\) go to \(O\), adjoin to \(J\)
the original leaves at those vertices. Call the resulting tree the
\emph{body}. It has at most \(S\) vertices. If all of \(J\) goes to
\(H\), the body uses \(I-P\) high vertices. Deleting each selected
midpoint and tip removes one vertex of each colour. If \(A\) goes to
\(H\) and \(B\) to \(O\), or conversely, the body therefore uses respectively
\begin{equation}\label{eq:flow-body}
 w_H=|A|-P=\tau+1-P,\qquad w_O=|B|-P=\rho+1-P
\end{equation}
high vertices, and \(w_H+w_O=S\). Also
\[
 I-\tau=1+I_B-M_B\le 1+|V(J)\cap B|\le |J|\le S .
\]
Indeed each selected arm at an \(A\)-parent contributes one to both
\(I_B\) and \(M_B\), and \(J\) contains such a parent.

Each selected arm uses exactly one further high vertex in our placement.
A high midpoint allows
us to defer its tip. A high parent can also use an ordinary midpoint
if we place the tip at a high vertex at once. Once all arms are
placed in these ways, every deferred leaf has a high parent and can
be restored greedily.

\begin{lemma}\label{lem:pay}
Suppose the body occupies \(w\) high and \(z\) ordinary vertices.
Consider any \(q\) of the selected arms, with quotas restricted to
these arms. If they cannot be placed simultaneously as above, there
is a nonempty set of their parents, called active, of total restricted
quota \(J'\), and there are nonnegative integers \(c_H,c_O\) with
\[
 c_H+c_O\le J'-1,\qquad
 d_H(x)\le w+c_H\quad\text{at every active parent's image }x.
\]
Either some active parent has ordinary image or \(J'>P_B\).
In particular the arms fit if the parents with \(d_H(x)<w+q\)
all have high images and their restricted quotas sum to at most \(P_B\).
\end{lemma}

\begin{proof}
Join a source to each parent of positive restricted quota by an arc of
that capacity. Each unused high vertex has a unit arc to the sink.
Split each unused ordinary vertex into an entrance and an exit joined
by a unit arc. Give capacity \(q+1\) to the arcs following host
edges from parents to unused high vertices, from high parents to
ordinary entrances, and from ordinary exits to unused high vertices.
An integral flow of value \(q\) places the arms, since both kinds of
path draw on the same unit capacities at high vertices and the split
vertices prevent reuse of ordinary midpoints.

Otherwise take a cut of capacity below \(q\). The parents on the
source side are active. The source arcs across the cut cost \(q-J'\),
so the numbers \(c_H,c_O\) of high and ordinary unit arcs cut satisfy
the stated bound. Every high neighbour of an active parent is occupied
or has its unit arc cut.

Suppose all active parents have high images and \(J'\le P_B\).
Choose one such image \(x\). It has at most \(w-1+c_H\) high neighbours
since \(x\) itself is occupied. Its unused ordinary neighbours whose
unit arcs are uncut form a set \(D'\) with
\[
 |D'|\ge k+1-w-z-c_H-c_O>0,\qquad |N_H(D')|\le w+c_H.
\]
Indeed all their exits lie on the source side. Applying
\(|D'|\le2|N_H(D')|-1\) gives
\[
 k+2\le 3w+z+3c_H+c_O\le 3S+3P_B-3<k+2,
\]
a contradiction.
\end{proof}

\subsection{Splitting the tree at a vertex of large degree}
From here through Section~\ref{sec:cross} assume \(S\le10^{-5}k\).
Since \(S\ge |J|\ge1\), this forces \(k\ge10^5\) and \(P\ge0.49999k\). Set
\[
 b_*=0.15k,\qquad t=0.0006k,\qquad D=0.075k.
\]
Our aim is to bound the number of high vertices with very few
ordinary neighbours. The first step is to exploit a single vertex
with many neighbours in a suitable subset of \(H\). If one parent
has large quota we can place it at this vertex and save its arms
until last, as in the large-degree argument of \cite[Section~1]{HRSW}.
For small quotas we split the tree there and use the first part
to locate a possible obstruction to matching the midpoints.

\begin{lemma}\label{lem:flow-split}
Suppose \(K\subseteq H\) induces minimum degree at least \(D\) and
\(d_H(v)\ge I-t\) for every \(v\in K\). Every \(x\in H\) has fewer
than \(I+b_*/2\) neighbours in \(K\).
\end{lemma}

\begin{proof}
Suppose \(x\) has at least that many neighbours in \(K\).
We can put any chosen vertex of \(J\) at \(x\) and grow the rest in
\(K\), since \(D>S\). We keep \(x\) occupied even if it lies in \(K\).
If some vertex has quota at least \(2t\), choose it. Give the other
parents distinct high midpoints first. Before each choice fewer than
\(|J|+P-2t=I-2t\) high vertices are occupied. The arms at \(x\) now
fit directly since the entire core uses only \(I\) vertices.

Assume all quotas are below \(2t\). Weight \(J\) by the quotas and take
a vertex \(r\) such that every component of \(J-r\) has weight at most
\(P/2\). Moving towards a heavier component until none exists finds
such a vertex, since no step can be reversed. Group components into
a first family until its weight reaches \(P/4\). This weight is below
\(3P/4\), so the remaining family has weight above \(P/4-2t>P/5\).
Place \(r\) at \(x\) and grow the first family in \(K\).

For any completion of \(J\) in this way, try to match the \(P\) arms to
unused high neighbours of their parents. Each list has size at least
\(I-t-|J|=P-t\). A deficient set in Hall's theorem thus contains
more than \(P-t\) arms. The union \(R'\) of their parents' full high
neighbourhoods, including occupied vertices, has size at most
\(P-1+|J|=I-1\).

Fix a set \(R\subseteq H\) of size at most \(I\) containing the full
high neighbourhoods for all but at most \(t\) arms of the first
family. If there is no such set, every greedy completion works.
Otherwise any prospective \(R'\) shares with \(R\) the full neighbourhood
for some first-family arm, since \(P/5>2t\). Its parent is already
fixed in \(K\), so \(|R'\cap R|\ge I-t\) and \(|R'\setminus R|\le t\).
It suffices to place more than
\(t\) arms of the second family with parents in
\[
 L=\{v\in K: |N_H(v)\setminus R|>t\},
\]
since none of them could belong to the deficient set.
Put \(Q=K\setminus(R\cup L)\). Every vertex of \(K\setminus L\)
sees at least \(I-2t\) vertices of \(R\) and misses at most \(2t\) there.

\emph{If \(|Q|\ge I+b_*/10\)}, take \(Q_0\subseteq Q\) of size
\(\lceil I+b_*/10\rceil\le k\). Delete from \(R\) the vertices missing
more than \(b_*/10\) neighbours in \(Q_0\), losing at most \(20tk/b_*\)
vertices. The remaining set \(R_0\) has minimum degree into \(Q_0\) at
least \(I\), and the reverse minimum is at least
\(I-2t-20tk/b_*>k/3\). Start afresh, embedding \(J\) greedily with
\(A\) in \(R_0\) and \(B\) in \(Q_0\). The two sets are disjoint.
Give the \(B\)-parents high midpoints in \(R_0\) first, using
\(S+P_B<k/3\). Then the \(A\)-parents can take their midpoints in
\(Q_0\) since at most \(I-1\) vertices are occupied before each choice.

\emph{Suppose now that \(|Q|<I+b_*/10\).} Then
\(|K\setminus L|\le|R|+|Q|\le2k\). Repeatedly delete vertices of
current degree below \(2S\) in \(G[L]\), obtaining a deleted set \(W\).
The sum over \(W\) of original degrees in \(G[L]\) is at most
\(4S|W|\), by counting edges at the first deletion of an endpoint.
Each vertex of \(K\setminus L\) sends at most \(t\) edges to
\(W\setminus R\). Since \(|W|\le |W\setminus R|+|R|\) and \(|R|\le k\),
\[
 D|W\setminus R|\le 4S|W|+2tk,\qquad
 |W\setminus R|\le\frac{4S+2t}{D-4S}k<0.017k .
\]
If \(x\) has at least \(0.025k\) neighbours in \(L\setminus R\),
more than \(S\) survive. Start each remaining component at a fresh
such neighbour and grow it in the survivor, always avoiding the
earlier images. This puts the whole second family in \(L\).

\emph{In the remaining case}, counting the neighbours of \(x\) in the
partition \(L\setminus R,Q,R\cap K\) of \(K\) gives at least
\(b_*/2-0.025k=0.05k\) in \(Q\) and at least
\(b_*/2-0.025k-b_*/10=0.035k\) in \(R\cap K\).
Let \(R_1\) consist of the vertices of \(R\cap K\) seeing at least
half of \(Q\). At most \(4t\) are lost since each vertex of \(Q\)
misses at most \(2t\) in \(R\). As \(|Q|/2>t\), we have \(R_1\subseteq L\).
The degrees across \(Q,R_1\) are at least \(|R_1|-2t\) and \(|Q|/2\),
both larger than \(S\). Also \(x\) has at least \(0.035k-4t>S\)
neighbours in \(R_1\) and more than \(S\) in \(Q\). In each remaining
component put the colour of greater total quota (either in a tie)
in \(R_1\) and grow greedily across \(R_1,Q\). This
puts weight at least \(P/10>t\) in \(L\). Hall's theorem now completes
the core, and we restore the original leaves.
\end{proof}

\subsection{Counting exceptional vertices}
For \(x\in H\) and \(y\in O\) put
\[
 f_H(x)=(\tau-d_H(x))_+,\qquad f_O(y)=(\rho+1-d_H(y))_+,
 \qquad F_H=\sum_H f_H,\quad F_O=\sum_O f_O.
\]
Write \(X_*=\{x\in H:d_H(x)\ge I+b_*\}\) and
\(Y_*=\{x\in H:d_H(x)<I-t\}\). We claim
\begin{equation}\label{eq:flow-count}
 k|X_*|\le 0.91 F_H.
\end{equation}
Delete vertices of current degree below \(D\) from \(G[H\setminus Y_*]\)
until none remain eligible. Write \(K\) for the survivors and
\(W=H\setminus K\). Edges to \(Y_*\) cost at most \(k|Y_*|\), and edges
at deleted vertices within \(H\setminus Y_*\) contribute at most
\(2D|W\setminus Y_*|\) to their original degree sum. Thus
\[
 (I-t-2D)|W\setminus Y_*|\le k|Y_*|,\qquad |W|\le4|Y_*|,
\]
as \(I-t-2D\ge0.34939k\). By Lemma~\ref{lem:flow-split}, each vertex
of \(X_*\) has at least \(b_*/2\) neighbours in \(W\).

Neither \(G[X_*]\) nor the bipartite graph between \(X_*\) and
\(W\setminus X_*\) contains a subgraph of minimum degree at least
\(S\). In either case we could grow \(J\) there with \(A\) in \(X_*\),
putting all of \(J\) in \(H\). Only \(B\)-parents could have fewer than
\(|J|+P=I\) high neighbours, so Lemma~\ref{lem:pay} would place all
arms. Counting edges at their first deletion below degree \(S\) gives
\[
 (b_*/2)|X_*|\le 2S|X_*|+S(|X_*|+|W|).
\]
Finally \(f_H\ge t-S\) on \(Y_*\), since \(\tau\ge I-S\). Hence
\[
 k|X_*|\le \frac{4kS}{(b_*/2-3S)(t-S)}F_H
 \le \frac{4\cdot10^{-5}}{0.07497\cdot0.00059}F_H
 \le 0.91 F_H,
\]
as claimed.
\section{Controlling the deficits at arm parents}\label{sec:cross}

We finish the proof of Theorem~\ref{thm:arm}, continuing with
$S\le10^{-5}k$ and the notation of Section~\ref{sec:flow}.
A parent with few high neighbours may need
to receive its arms early, before other parents use up its choices.
We shall arrange that whenever an $A$-parent has deficit $j$, at least
$j$ arms at other $A$-parents can wait. It will suffice to control the
total quota on a growing subtree.

Put $Z_*=\{y\in O:d_H(y)<k/3\}$. Consider the two placements across
the edges between $H$ and $O$ shown below. In each, $R$ is the shore
for colour $A$, $Q$ the shore for colour $B$, and $f$ measures the
deficit of an image in $R$. The last column recalls~\eqref{eq:flow-body}.
\[
\begin{array}{cclc}
 R & Q & f(x)\quad(x\in R) & \text{high vertices used by the body}\\
 \midrule
 H & O\setminus Z_* & f_H(x)=(\tau-d_H(x))_+ & w_H=\tau+1-P\\
 O & H & f_O(x)=(\rho+1-d_H(x))_+ & w_O=\rho+1-P
\end{array}
\]
In each placement the body has order at most $S$ and contains every
selected arm parent. The restriction to $O\setminus Z_*$ in the first
placement will let us choose all midpoints at $B$-parents directly.

\subsection{Nested subtrees and nested subgraphs}

Fix either placement. Weight each $A$-parent in its body by its
selected quota and give all other vertices weight zero. The total
weight is $m=P_A\ge k/5$. For $0\le i\le m$ put
\[
 a_i=\left\lfloor\frac{10Si}{k}\right\rfloor .
\]
We first find nested subtrees $T_1\subseteq\cdots\subseteq T_{m+1}$
ending with the entire body, such that
\begin{equation}\label{eq:cross-order}
 |T_{i+1}|\le 1+a_i\quad(0\le i\le m),\qquad
 \operatorname{weight}(T_j)\ge j\quad(1\le j\le m).
\end{equation}

Take the cyclic list of visits in a walk traversing each edge once
in each direction, omitting the repeated last vertex. Use one entry
for a singleton. The length $s$ of the list is at most $2S$. Credit each
vertex's weight to just one of its occurrences. Subtract $m/s$
from every entry and rotate the list to start just after a minimum
partial sum. The centred sum is zero, so all partial sums after
rotation are nonnegative, including those crossing the old end.
Consequently the first $p$ entries visit a connected set of weight
at least $pm/s$.

For $0\le i<m$ take $T_{i+1}$ induced by the vertices visited in the
first $p=\lfloor si/m\rfloor+1$ entries. This gives weight strictly
greater than $i$, hence at least $i+1$, with $p\le 1+a_i$ since
$s/m\le10S/k$. The final size bound holds since $a_m\ge2S$.
In particular $T_1$ consists of one $A$-parent of positive quota.
Consecutive subtrees may coincide.

Now start with the bipartite graph of all edges between $R$ and $Q$.
Process levels $i=m,m-1,\dots,0$, retaining only the graph left by
the preceding level. At level $i$ first remove every remaining
$x\in R$ with $f(x)>i$. Call these removals forced. Then repeatedly
delete a vertex on either shore of current degree less than $a_i$,
until none remains. Call these degree deletions. Write $K_i$ for
the graph left at this level, so
$K_0\subseteq K_1\subseteq\cdots\subseteq K_m$.
At level zero there are no degree deletions, even of isolated vertices.

\begin{lemma}\label{lem:cross-empty}
In each placement $K_0$ has no vertex of $R$.
\end{lemma}

\begin{proof}
Otherwise map $T_1$ to such a vertex. In increasing order of $i$
from $1$ to $m$, extend the embedding of $T_i$ to $T_{i+1}$ inside
$K_i$. Grow outwards from $T_i$, so each added vertex has exactly
one earlier neighbour. By~\eqref{eq:cross-order} at most $a_i$
images are already occupied, including that neighbour's image,
which cannot block itself. The minimum degree $a_i$ therefore
suffices, and if $a_i=0$ no growth is needed.

Give each selected arm at an $A$-parent the deficit of the parent's
image. Every such deficit $j$ is at most $m$. For $j>0$, the
subtree $T_j$ was embedded in $K_{j-1}$, where every surviving
vertex of $R$ has deficit at most $j-1$. Thus $T_j$ excludes the
parent in question and supplies at least $j$ arms at $A$-parents
of strictly smaller deficit.

For $R=H$, first choose distinct unused high midpoints for the arms
at $B$-parents. The parents' images lie in $O\setminus Z_*$ and
$S+P_B<k/3$. Then choose high midpoints for the arms at $A$-parents
in nonincreasing order of deficit. Before choosing one of deficit
$j$, at least $j$ arms of smaller deficit and the present arm remain.
At most $w_H+P-j-1$ high vertices are occupied, one of them the
parent itself. Thus at most
$w_H+P-j-2=\tau-j-1$ of its at least $\tau-j$ high neighbours are
unavailable. This places every midpoint.

For $R=O$ apply Lemma~\ref{lem:pay} to all $P$ arms. If they cannot
be placed, the active set contains an $A$-parent, since all
$B$-parents have high images and their total quota is $P_B$.
Let $j$ be the least deficit among the active $A$-parents. At least
$j$ arms of smaller deficit at $A$-parents are inactive, so the active
quota $J'$ is at most $P-j$. The image $x$ of an active $A$-parent
of deficit $j$ then satisfies
\[
 w_O+P-j=\rho+1-j\le d_H(x)\le w_O+c_H
 \le w_O+J'-1\le w_O+P-j-1,
\]
a contradiction. Hence the flow places the arms.

In either case all leaves still to be placed have high parents and
can be restored. This contradicts the choice of $G$.
\end{proof}

\subsection{Counting the lost edges}

A forced removal may discard many edges. The point of using all
levels is that a degree deletion at level $i$ discards at most
$10Si/k$ edges. We can sum these costs in terms of the original
deficits.

For each placement let $L_R$ count the edges lost at degree deletions,
counting an edge only if still present at the deletion. Write
$F_R=\sum_{x\in R}f(x)$.
\begin{lemma}\label{lem:cross-loss}
For both $R=H$ and $R=O$ we have
\[
 L_R\le\frac{100S}{k}\bigl(F_R+k(|X_*|+|Z_*|)\bigr).
\]
\end{lemma}

\begin{proof}
Let $D_i$ be the set of all vertices removed from level $m$ down
through level $i$, for $1\le i\le m$. At most
$n_i=|\{x\in R:f(x)\ge i\}|$ of them were forced. A forced vertex
has at most $k$ neighbours across the original cut $(H,O)$.
For an ordinary vertex this is immediate. A forced high vertex
has $d_H<\tau<k$, so it has an ordinary neighbour and degree exactly
$k$ by minimality.

Outside $X_*\cup Z_*$ the original degree across this cut is at least
$k/3$. Indeed each high vertex outside $X_*$ has at least
$k-I-b_*\ge0.34999k$ ordinary neighbours. Sum the original degrees
across the cut over $D_i$. Each edge present at the outset and
incident to $D_i$ is counted at most twice and can be charged to the
first deletion of an endpoint. A degree deletion costs at most $10S$
edges. Only the placement $R=H$ omits edges initially, at most
$k|Z_*|/3$, and each has at most one endpoint in $D_i$. Hence
\[
 \frac{k}{3}\bigl(|D_i|-|X_*|-|Z_*|\bigr)
 \le 2kn_i+20S|D_i|+k|Z_*|/3 .
\]
Since $1/3-20S/k>0.33$, this gives
$|D_i|\le10(n_i+|X_*|+|Z_*|)$.
A vertex deleted by degree at level $j$ belongs to $D_i$ for
$1\le i\le j$ and costs at most $10Sj/k$ edges. Therefore
\[
 L_R\le\frac{10S}{k}\sum_{i=1}^m |D_i|,\qquad
 \sum_{i=1}^m n_i=\sum_{x\in R}\min\{f(x),m\}\le F_R.
\]
Using $m\le k$ proves the bound.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:arm}]
We count the edges between $H$ and $O$ from both sides. A positive
deficit on the high side gives at least $\rho+1$ ordinary neighbours,
whereas a positive deficit on the ordinary side permits at most
$\rho$ high neighbours. To retain most of each deficit in the count,
we keep a gap of $0.05$ between the two comparison values.

For $R=O$ each ordinary vertex of zero deficit disappeared by
Lemma~\ref{lem:cross-empty}. Neither it nor its high neighbours
could be forced, so all its incident edges count towards $L_O$.
For $f_O(y)\ge1$ we have
$d_H(y)=\rho+1-f_O(y)\le\rho+0.95-0.95f_O(y)$.
Thus
\[
 e(H,O)\le(\rho+0.95)o-0.95F_O+L_O .
\]

For $R=H$ every high vertex $x$ of positive deficit has
$d_O(x)\ge k-\tau+f_H(x)=\rho+1+f_H(x)$. The zero-deficit
vertices together have at most $L_H+k|Z_*|/3$ ordinary neighbours
counted with multiplicity, by the same deletion argument allowing
for the initially omitted edges. For each such $x$ outside $X_*$
the shortfall of $d_O(x)$ from $\rho+1$ is at most
\[
 d_H(x)-\tau\le b_*+S\le0.15001k<0.43d_O(x),
\]
since $I-\tau\le S$ and $d_O(x)\ge0.34999k$. Allowing a shortfall
of $k$ on each vertex of $X_*$ gives
\[
 e(H,O)\ge(\rho+1)h+F_H-k|X_*|-0.43\bigl(L_H+k|Z_*|/3\bigr).
\]

By~\eqref{eq:flow-count}, $k|X_*|\le0.91F_H$. Also
$k|Z_*|\le6.1F_O$ since $\rho+1=P+w_O\ge0.49999k$.
Lemma~\ref{lem:cross-loss} and $S\le10^{-5}k$ give
\[
 L_H+L_O\le0.001(2.82F_H+13.2F_O)\le0.014(F_H+F_O).
\]
Combining the two counts and using $h\ge o$, we obtain
\begin{align*}
 0.05h+F_H+0.95F_O
 &\le k|X_*|+0.43k|Z_*|/3+L_H+L_O\\
 &\le 0.924F_H+0.889F_O .
\end{align*}
This is impossible since $h>0$.
\end{proof}
\section{Cores with few terminals}\label{sec:low}

Few terminals keep the levels of the core narrow. The original leaves
can still force large bandwidth. For example, start with a path on
$2r$ vertices, $r\ge5$, and attach $r-3$ leaves at each end. Then
$k=4r-7$, $a=2r-3$ and $\ell=a-3$, so $E=3$. There are no pure arms.
For large $r$ Theorem~\ref{thm:leaf} applies, although neither
Theorem~\ref{thm:colour} nor Theorem~\ref{thm:arm} does.
Each end of the original path has degree $r-2$, forcing bandwidth
at least $(r-2)/2$.
We shall use the bandwidth of the core to locate dense sets of high
vertices. Vertices of the core carrying no leaves can then join
different sets through ordinary vertices.

\begin{lemma}\label{lem:low}
There is no sequence of minimal median hosts omitting $T$ with
$k\to\infty$, $\eta_A,\eta_B\ge0$, $E=o(k)$ and $\ell(N)=o(k)$.
\end{lemma}

\begin{proof}
Suppose such a sequence exists. We have $I=k/2+o(k)$.
Each level of a rooted $N$ has at most $\ell(N)$ vertices, by choosing
a distinct descendant terminal for each vertex in the level.
A breadth-first order of $N$ thus puts the ends of each edge within
$2\ell(N)=o(I)$ positions of one another.

If $X=o(k)$ along a subsequence, insert each vertex's original leaves
immediately after it in this order. Two consecutive levels with
their leaves occupy at most $4\ell(N)+X=o(k)$ positions. This bounds
$\bw(T)$, the least possible maximum edge length in a numbering of
the vertices by consecutive integers. Since
$\ell(T)=(k-2-E)/2\ge k/3$ eventually, the bandwidth result for
trees with a positive proportion of leaves \cite[Proposition~5.1]{BW}
with $\delta=1/3$ rules out this subsequence.

We may therefore assume $X\ge\alpha k$ for fixed $\alpha>0$.
Since
$Z_A+Z_B\ge X$, we have at least $\alpha k$ zeros. They are the
vertices we can afford to place outside $H$.

\smallskip
\noindent\emph{The graph on the high vertices.}
A copy of $N$ in $G[H]$ would extend to $T$ by restoring the leaves.
By \eqref{eq:orders-high}, the average degree of $G[H]$ is at least
$I-1-E=I-o(I)$, while every nonempty induced subgraph has average
degree at most $I-2$. Also, since $I=k/2+o(k)$, the estimates in
\eqref{eq:orders-dev} give
\begin{equation}\label{eq:low-profile}
 h-|O|=o(h),\qquad \sum_{x\in H}(d_G(x)-k)=o(kh),\qquad
 \sum_{y\in O}|d_H(y)-I|=o(kh).
\end{equation}

We claim that there are disjoint sets $U_i\subseteq H$ with
\begin{equation}\label{eq:low-sets}
 \sum_i|U_i|=h-o(h),\qquad |U_i|=I+o(k),\qquad
 \delta(G[U_i])\ge I-o(k)
\end{equation}
uniformly in $i$. To prove this, first discard vertices of $H$ with
degree above $2k$ in $G$. Their degree sum is $o(kh)$ by
\eqref{eq:low-profile}. We use \cite[Theorem~1.3, (i) implies (iv)]{BW} in the following
form. For a sequence of $t$-edge trees of bandwidth $o(t)$, $t\to\infty$,
every $n$-vertex graph omitting the corresponding tree can be split
by deleting $o(tn)$ edges into components with vertex covers of
size at most $3t$, uniformly in $n$. Apply this to the remaining
graph on high vertices with tree $N$ and $t=I-1$. This costs $o(Ih)$
edges.

Repeatedly remove a vertex of current degree below $I/4$.
If $j$ are removed, \eqref{eq:orders-high} gives
\[
 Ih-o(Ih)\le Ij/2+(I-2)(h-j),
\]
so $j=o(h)$. Each remaining component has order between $I/4$ and
$100I$. Indeed it inherits a cover of size at most $3I$ and has
maximum degree at most $2k$. The vertices outside the cover each
send at least $I/4$ edges to it.

\smallskip
\noindent\emph{Bounding a matching.}
For bounded-degree trees in cut-dense hosts, Pokrovskiy
\cite[Lemmas~5.4--5.5]{PokCut} uses a matching in the reduced graph
and applies K\H{o}nig's theorem in the bipartite case.
We use both orientations of a regular pair via \cite[Lemma~3.1]{BW},
with tree $N$, edge count $t=I-1$ and $\gamma=\beta$.
Fix $0<\beta,p<1$ and
$0<\eps<\beta p/200$. Let $F$ be a connected graph on a bounded
number of disjoint clusters of common size $s\ge cI$, $c>0$ fixed.
Each edge must represent an $\eps$-regular pair of density at least
$p$ in the same host subgraph. Take $m$ oriented edges of $F$, allowing
both orientations but using each cluster at most once as a tail and
at most once as a head. Then that subgraph contains
$N$ for large $t$ if either
\begin{enumerate}[label=\textup{(\roman*)}]
\item $F$ is nonbipartite and $ms\ge(1+\beta)t$, or
\item $F$ is bipartite, all tails are on one side and
$ms\ge\max(I_A,I_B)+\beta t$.
\end{enumerate}
The breadth-first order has the cut property of \cite[Lemma~1.4]{BW}.
Let $w=o(t)$ be the maximum parent--child gap. If a vertex after a
cut has an ancestor before the cut at distance at most $r$, summing
gaps places it among the next $rw$ vertices. Restriction to a rooted subtree
can only shorten the gaps.
Also $I_A,I_B=I/2+o(I)$, since the degree sum on each side of $N$
is $I-1$ and $\sum_{v\in N}|d_N(v)-2|=2\ell(N)-2$.

Apply Szemer\'edi's regularity lemma \cite[Theorem~5.11]{HP} within
each remaining component with precision $\eps$ and at least $1/\eps$
clusters. Retain just the regular pairs of density at least $p$,
isolating exceptional vertices. In a component of order $n$ this
discards $O((p+\eps)n^2)$ edges, including those within clusters.
For fixed parameters the cluster count is bounded and $s\ge cI$
uniformly for some $c>0$. We take successive fixed choices
$\beta,p\downarrow0$ with $\eps<\beta p/200$, passing to each choice
only when $I$ is large enough for $\max(I_A,I_B)\le I/2+\beta I$,
regularity and the criterion with its resulting cluster bounds.
The total loss is $o(Ih)$ since
$n\le100I$ and the orders sum to at most $h$.

Let $F$ be a component of a reduced graph of the retained pairs.
Take a maximum matching of size $m$ in its bipartite double cover,
with both orientations of each edge running from left to right.
Then
\[
                         ms<(1+4\beta)I.
\]
Otherwise the matching gives (i) if $F$ is nonbipartite. If $F$ is
bipartite, at least half the edges of the matching start in the same
part of $F$. Their capacity is at least $I/2+2\beta I$, giving (ii)
for large $I$ at fixed $\beta$. Both cases would embed $N$ in $G[H]$.

By K\H{o}nig's theorem take a cover of size $m$ in the double cover.
Let $u,v$ count the original vertices in clusters selected twice and
once, respectively, so $2u+v=ms$. A cluster with neither copy
selected sees only clusters selected twice. Thus if $n_F$ is the
total order in $F$ and $e_F$ the number of retained edges there,
\[
 2e_F\le 2un_F-u^2+v^2
       =(2u+v)n_F-u^2-v(n_F-v).
\]
Indeed every edge either meets the first $u$ vertices or lies within
the next $v$.

The retained edges form a subgraph on these vertices, so
\eqref{eq:orders-high} gives $In_F-2e_F\ge0$. These deficits, counting
all discarded and exceptional vertices as isolates, sum to $o(Ih)$.
By averaging, all but $o(h)$ vertices lie in groups $F$ with
$2e_F\ge(1-o(1))In_F$ uniformly. For these groups $n_F\le100I$,
so the last bounds give
\[
 2u+v=I+o(I),\qquad u^2+v(n_F-v)=o(I^2).
\]
Hence $u=o(I)$, $v=I+o(I)$ and $n_F=I+o(I)$. The total number of
missing incidences in each group is $n_F^2-2e_F=o(I^2)$.
Removing $o(I)$ vertices per group by averaging gives
\eqref{eq:low-sets}. It also follows from \eqref{eq:orders-high}
that only $o(kh)$ edges of $G[H]$ lie outside the interiors of the
$U_i$, since their interiors already account for $(1-o(1))Ih/2$
edges.

\smallskip
\noindent\emph{Placing the zeros.}
Write $U=\bigcup_i U_i$. By \eqref{eq:low-profile} the total degree
of $H\setminus U$ in $G$ is $o(kh)$. Thus all but $o(h)$ ordinary
vertices have at least $I-o(k)$ neighbours in $U$, uniformly.
Restrict attention to these ordinary vertices. Fix
\[
 0<\sigma<\min\{\alpha/10,1/100\},\qquad
 s_0=\lceil\sigma k\rceil,\qquad \theta=\sigma/1000,\qquad
 \sqrt\lambda=\theta/1000.
\]
Call such a vertex \emph{spread} if it has at least $\lambda k$
neighbours in $U\setminus U_i$ for every $i$.

Suppose first that at least $\theta h$ of the vertices under
consideration fail this condition. Assign each to a witnessing set
$U_i$. As there are at most $3h/k$ sets, some $U_i$ receives at
least $\theta k/3$ vertices. Choose $\lfloor\theta k/4\rfloor$ of
them as $W$. Each misses at most $\lambda k+o(k)\le2\lambda k$
vertices of $U_i$. Remove from $U_i$ those missing more than
$\sqrt\lambda k$ vertices of $W$, losing at most $2\sqrt\lambda k$
vertices. Put $\lfloor\theta k/16\rfloor$ zeros of one colour in $W$
and all remaining vertices of $N$ in the trimmed $U_i$. There are
enough such zeros since one colour has at least $\alpha k/2$.
Each side has more than $\sqrt\lambda k$ spare places, and the zeros
chosen are independent. Hence greedy parent-first placement works,
and we restore the leaves at high vertices.

Otherwise the ordinary vertices that are not spread, including those
initially excluded, send at most $(\theta+o(1))kh$ edges into $H$.
Apart from $o(h)$ exceptions, vertices of $U$ have at most $I+o(k)$
high neighbours by the bound on edges outside the interiors.
They therefore have at least $k/3$ ordinary neighbours.
At most $(12\theta+o(1))h$ vertices in $U$ have fewer than $k/8$
spread neighbours, since each nonexceptional one of these has at least
$k/12$ other ordinary neighbours. As there are $(1+o(1))h/I$ sets,
some $U_i$ contains at most $s_0/4$ such vertices. Remove them to
obtain a set of minimum internal degree at least $I-s_0/3$.

Root $N$ at a centroid. On each downward path from the root take the
first nonroot zero of degree two in $N$, if present. The distinct
vertices so obtained have disjoint descendant subtrees. There are
at most $\ell(N)=o(k)$ of them, and each subtree has order at most
$I/2$. Together they contain every nonroot zero of degree two, hence
at least $\alpha k-o(k)$ vertices since only $o(k)$ vertices of $N$
have degree different from two. Select subtrees until their total
order $q$ first reaches $s_0$, so $s_0\le q\le s_0+I/2$.

Embed the remaining connected tree of order $I-q$ greedily in the
trimmed $U_i$. Place each selected zero at a distinct spread neighbour
of its parent's image. Place its sole child at an unused neighbour in
$U\setminus U_i$, using the original $U_i$ before trimming.
Make all these choices before growing any of the subtrees. They
require only $o(k)$ vertices of either kind, even if several zeros
have the same parent. Now grow each subtree greedily inside the set
containing the child's image. Even if all go to one set, the total
demand including the fixed images there is at most
$q\le I/2+s_0<0.6I$, below its minimum internal degree.
Only zeros went to ordinary vertices, so restoring the leaves
gives $T$, a contradiction.
\end{proof}
\section{Many terminals in the core}\label{sec:high}

For the rest of the main text we select \emph{every} pure arm.
Thus $P$ counts all terminals of load one.
In the appendices we return to an arbitrary selection.

A terminal of $N$ has positive load. We shall use repetitions of a
single load to compare
neighbourhoods on opposite sides of an edge. In the case of load one
the comparison will be accurate enough to control even the number of
leaves in excess of the first at each vertex.

For $x\in H$ and $y\in O$ write
\[
 U_x=N_H[x],\qquad A_y=N_H(y),\qquad u(x,y)=|A_y\setminus U_x|.
\]
In sums indexed by $x,y$ we take $x\in H$ and $y\in N_O(x)$.
A third index $z$ ranges over $N_O(x)$ independently of $y$.

\begin{lemma}\label{lem:moments}
Fix $\lambda>0$ and a positive integer $t$. Consider a sequence of
minimal median hosts omitting $T$, with $k\to\infty$,
$\eta_A,\eta_B\ge0$ and $E=o(k)$. Suppose that at least $\lambda k$
terminals have load exactly $t$. With $\theta=(E/k)^{1/t}$ we have
\[
 \sum_{x,y}u(x,y)^t=O(Ehk^t),\qquad
 \sum_{x,y}u(x,y)=O(\theta hk^2).
\]
There are sets $U\subseteq H$ and $V\subseteq O$, both of size
$k/2+O(\theta k)$, with $O(\theta k^2)$ missing pairs in total
inside $U$ and between $U$ and $V$.

In particular, if $P\ge\lambda k$, we may take $t=1$, so the errors
in the sizes and pair count are $O(E)$ and $O(Ek)$ respectively.
In this case we also have
\begin{align}
 \sum_{x\in H}\bigl(|d_H(x)-k/2|+|d_O(x)-k/2|\bigr)
     &=O(Eh),\label{eq:high-degrees}\\
 \sum_{x,y}|U_x\triangle A_y|&=O(Ehk),\label{eq:high-cross}\\
 \sum_{x,y,z}|A_z\setminus A_y|&=O(Ehk^2).\label{eq:high-columns}
\end{align}
The implicit constants depend only on $\lambda$ and $t$.
\end{lemma}

\begin{proof}
Choose the colours so that at least $\lambda k/2$ of the specified
terminals have colour $B$. Root $T$ at the neighbour in $N$ of one of
these terminals. This vertex has colour $A$ and is not itself a
terminal since $I>2$. As in Section~\ref{sec:orders}, use $H$ for $A$
and $V(G)$ for $B$, requiring every nonleaf child and requiring each
original leaf precisely at an ordinary parent.

Each of these colour-$B$ terminals gives the same rooted fragment $F_t$, consisting
of its parent, the terminal and its $t$ leaves. We have $C_{F_t}=h+to$.
The fragments are edge-disjoint even when parents coincide.
Their excesses therefore add to at most $\Delta(T)$ by
Lemma~\ref{lem:jump}. There are at least $\lambda k/2$ equal
contributions, so Lemma~\ref{lem:profile} gives
\begin{equation}\label{eq:high-saving}
 C_{F_t}-B_{F_t}\le\Delta(F_t)
 \le \frac{2\Delta(T)}{\lambda k}
 \le \frac{2Eh}{\lambda k}.
\end{equation}

\smallskip
\noindent\emph{A saving in the prefix count.}
In a random order starting at $x\in H$, call a neighbour invalid if
the suffix starting there cannot supply the terminal and its required
leaves. Every high neighbour is valid. For an ordinary neighbour $y$,
the probability of invalidity is $\min\{1,t/|A_y|\}$, by the rank of
$y$ among itself and $A_y\setminus\{x\}$. Summing over $x$, the
expected invalid counts total at most $to$. After reversing the tail
the prefix count for $F_t$ is at most the old invalid count plus one.
Indeed the last valid neighbour in the original order now supplies
a copy through its position, and the bound holds by convention if
there is none.

For each $t$-set $L\subseteq A_y\setminus U_x$, require that the last
$t+1$ positions of the old order restricted to
\[
 (N_G(x)\cup A_y)\setminus\{x\}
\]
be occupied by $L$ in any order followed by $y$. This has probability
at least $(2k)^{-t-1}$ since $x$ touches $O$ and hence has degree $k$.
For fixed $x$ these events are disjoint. The last neighbour of $x$
determines $y$ and the restricted order then determines $L$.
Now $y$ was invalid, but after reversal $y$ and $L$ complete the
fragment with just one counted neighbour of $x$. Thus we save at
least one. As reversal preserves the distribution,
\[
 (2k)^{-t-1}\sum_{x,y}\binom{u(x,y)}t
       \le h+to-B_{F_t}.
\]
Together with \eqref{eq:high-saving}, $E\ge1$ and at most $hk$
incidences this gives the first bound, using
$u^t=O_t(1+\binom ut)$. H\"older's inequality gives the second.

\smallskip
\noindent\emph{Comparing the neighbourhoods.}
Write $a_x=|U_x|$. For $a_x\le k/2$ we have $d_O(x)\ge k/2$,
and on each incidence at $x$,
\[
 k/2-a_x\le \bigl||A_y|-k/2\bigr|+u(x,y).
\]
The ordinary degree bound of Lemma~\ref{lem:profile} and $|A_y|<k$
therefore give
\[
 \frac{k}{2}\sum_{x\in H}(k/2-a_x)_+
 \le O(Ehk)+\sum_{x,y}u(x,y)=O(\theta hk^2).
\]
The mean degree in $G[H]$ is at most $I-2=k/2+E/2$ by
Lemma~\ref{lem:profile}. Hence $\sum_{x\in H}|a_x-k/2|=O(\theta hk)$.
Since $\sum_{x\in H}(d_G(x)-k)=O(Eh)$, both degree deviations in
\eqref{eq:high-degrees} together total $O(\theta hk)$.

Now $|U_x\setminus A_y|=a_x-|A_y|+u(x,y)$. Each endpoint occurs
in at most $k$ incidences by minimality, so
$\sum_{x,y}|U_x\triangle A_y|=O(\theta hk^2)$. Summing
\[
 |A_z\setminus A_y|\le u(x,z)+|U_x\setminus A_y|
\]
costs at most a further factor $k$. This proves
\eqref{eq:high-degrees}--\eqref{eq:high-columns} when $t=1$.

\smallskip
\noindent\emph{Choosing the two sets.}
Let $m(y)$ count missing unordered pairs inside $A_y$. Then
$2\sum_{y\in O}m(y)=\sum_{x,y}u(x,y)$. By averaging over $H$ choose
$x$ with
\[
 |a_x-k/2|+|d_O(x)-k/2|+
 \frac1k\sum_{y\in N_O(x)}
   \left(|U_x\triangle A_y|+\frac{m(y)}k\right)=O(\theta k).
\]
Here each $m(y)$ occurs fewer than $k$ times. Take $U=U_x$ and
$V=N_O(x)$. The display bounds the sizes and the number of missing
cross pairs. Since $|V|\sim k/2$, some $y\in V$ has
$|U\setminus A_y|=O(\theta k)$ and $m(y)=O(\theta k^2)$.
At most $m(y)+|U|\,|U\setminus A_y|$ pairs are missing inside $U$.
\end{proof}

\begin{lemma}\label{lem:high}
If $\ell(N)\ge ck$ for fixed $c>0$ in a sequence of minimal median
hosts omitting $T$, with $k\to\infty$, $\eta_A,\eta_B\ge0$ and $E=o(k)$,
then
\[
 X=O_c(E),\qquad P\ge\ell(N)-X\ge ck-O_c(E).
\]
\end{lemma}

\begin{proof}
Suppose first that at least $ck/2$ terminals have load at least two.
At most $ck/4$ have load above $\lceil4/c\rceil$. Thus, passing to a
subsequence if necessary, at least $\lambda k$ terminals of one colour
have the same fixed load $t\ge2$, where $\lambda>0$ depends only on $c$.
Their contribution to $X$ in that colour is at least $\lambda k$.
By the formula for $Z_C$, the same colour has at least $\lambda k$
vertices of load zero.

Use the sets of Lemma~\ref{lem:moments}. Discard vertices missing more
than $\sqrt\theta\,k$ neighbours in a required set, testing $U$ and
$V$ for vertices of $U$ and only $U$ for vertices of $V$.
This costs $O(\sqrt\theta\,k)=o(k)$ vertices. Assign
$\lfloor\min\{\lambda/2,1/8\}k\rfloor$ of the independent vertices
of load zero to the remaining ordinary set and all other core
vertices to the remaining high set. Both demands leave linear slack
since $I=k/2+o(k)$. Embedding parent first succeeds as no edge within
the ordinary set is required and each parent excludes only $o(k)$
choices. Every original leaf has a high parent, a contradiction.

Thus $P\ge ck/2$ eventually. Apply Lemma~\ref{lem:moments} with $t=1$.
Call a vertex good if it misses at most $LE$ neighbours in each
required set, with the same tests as above. Take $L$ large enough in
terms of $c$ that fewer than $ck/16$ vertices on each side fail.
Set
\[
 s=(I-|U|)_++\lceil LE\rceil+1=O_c(E).
\]
If $X\ge4s$, some colour has at least $2s$ vertices of load zero.
Choose the $s$ of these with the fewest pure arms attached to them.
Their average number of arms is at most the average over all the
zeros of that colour, so together they account for at most $P/2$.
Set aside
all pure midpoints whose parents were not chosen, say $p\ge ck/4$
midpoints. Removing these terminals leaves the core connected.

Place the chosen vertices in good $V$ and all other remaining
core vertices in good $U$. The demand on $U$ is
\[
 I-s-p\le |U|-p-\lceil LE\rceil-1 .
\]
Thus the deferred midpoints more than compensate for the bad vertices,
and $s=o(k)$ leaves linear slack in $V$. Again embed parent first.
At least $p+\lceil LE\rceil+1$ vertices of the full set $U$ are still
unused, now including the bad vertices. Each deferred midpoint needs
only its parent in the core, whose image is good in $U$. Such a parent
misses at most $LE$ choices, so we can place all the midpoints and
then restore all original leaves at high vertices. This contradiction
gives $X<4s$. Each terminal of load above one contributes at least
one to $X$, proving the remaining bound.
\end{proof}
\section{The number of parents of pure arms}\label{sec:anchor}

Many pure arms may start at the same vertex. To complete an embedding
we shall set aside linearly many arms, while the initial placement
will require \(O(E)\) distinct parents of our choice. The issue is
a shortage of high vertices in a nearly complete set. Sending an arm
through an ordinary vertex to a high vertex outside the set saves one
place. We look for disjoint paths of this kind. If a small cut blocks
them, we use the cut itself to find places for more parents.

\begin{lemma}\label{lem:anchor}
Consider a sequence of minimal median hosts omitting \(T\), with
\(k\to\infty\), \(\eta_A,\eta_B\ge0\) and \(E^2=o(k)\).
Suppose \(X=O(E)\) and the number \(P\) of all pure arms is at least
\(\alpha k\) for some fixed
\(\alpha>0\). Then the number \(r\) of their distinct parents is \(O(E)\).
\end{lemma}

\begin{proof}
Otherwise pass to a subsequence on which \(r/E\to\infty\).
By Lemma~\ref{lem:moments} applied at load one, there are
\(U\subseteq H\) and \(V\subseteq O\), each of size \(k/2+O(E)\),
with \(O(Ek)\) missing pairs inside \(U\) and between \(U\) and \(V\).
The colour with the most arms need not have the most parents.
Name the colours so that \(A\) contains \(r_A\ge r/2\)
distinct parents, and put
\[
 D=\lceil16k/r_A\rceil,\qquad M=|A|=I-2-\eta_B,\qquad
 \sigma=|A|-|B|=\eta_A-\eta_B.
\]
Thus \(ED=o(k)\) and \(2M=k+1+\sigma\). The quantity \(M\) counts
the high vertices needed for the core if \(\eta_B+2\) vertices of
colour \(B\) and load zero go to ordinary vertices and the rest go
to high vertices. By the degree sum in \(N\),
at most \(r_A/8\) of the \(r_A\) parents have core degree greater than \(D\).
Our \emph{special parents} will be distinct pure-arm parents of colour
\(A\), positive load and core degree at most \(D\). We designate one
arm at each. Since \(Z_A+Z_B=E+3+X=O(E)\) and \(r_A/E\to\infty\),
we can choose as many as any fixed multiple of \(E\) after excluding
all zeros. Together the \(O(E)\) chosen parents have \(O(ED)=o(k)\) core
neighbours, counting repetitions, including all their pure midpoints.

\smallskip\noindent
\emph{1. Completing the embedding.}
We describe the common last step of the constructions below. We use a
set \(Q\) of high vertices and a set \(Y\) of ordinary vertices, both of
size at least \(k/4\). Each vertex of \(Q\) misses at most \(0.01|Y|\)
vertices of \(Y\), and there are \(O(Ek)\) missing pairs in \(Q\).
The constructions first place \(o(k)\) vertices. Every core vertex
placed in \(Y\), apart from midpoints of completed arms, misses at
most \(m=O(E)\) vertices of \(Q\) and has all its own leaves placed.
Take \(m\) integral, rounding up if necessary.
Apart from the special parents, every parent of a pure arm will be
in \(Q\) or \(Y\), and only \(O(E)\) parents of colour \(A\) will be in
\(Y\).

To control adjacencies to the initial placement we shall sometimes
\emph{close} a set in a forest, repeatedly adding any vertex with at
least two neighbours already in the set. The closure has at most twice
the initial size, since each addition contributes at least two edges
to the induced forest. Each remaining vertex has at most one neighbour
in the closure. No terminal outside the initial set can be added.

First choose the special parents in the tree and specify which core
vertices other than pure midpoints will go to \(Y\). Their exact
images can wait. Now postpone
\(s=\lfloor\lambda k\rfloor\) pure arms, where
\(0<\lambda<\min(\alpha/2,1/100)\). Make this choice before growing
any forest. Exclude all arms at special parents, even those whose
designated paths may later be released. This leaves at least
\(\alpha k-o(k)\) arms. Their midpoints are terminals of positive
load, distinct from all arm parents since \(I>2\). None belongs to a
starting set for closure below, so each can wait with its tip.
Only \(O(E)\) of the \(r_A\) parents are special or assigned to
\(Y\). Since \(r_A/E\to\infty\), take one arm at each of \(m+1\)
other \(A\)-parents, all to be placed in \(Q\). A zero may itself be an
arm parent, which is why we count the parents placed in \(Y\). Fill the reserve from
either colour, allowing parents assigned to \(Y\).

The \emph{demand} on \(Q\) counts its positions occupied or still
needed before the final greedy addition of leaves. Charge one position
per postponed arm, for its midpoint or its tip. Each construction
bounds the demand by \(|Q|\). Embed the remaining core forest
in \(Q\), omitting the postponed midpoints, in parent-first order in
each component. We may avoid \(o(k)\) specified positions and all
vertices missing more than \(\sqrt{Ek}\) neighbours in \(Q\), again
\(o(k)\) vertices. For each vertex of this forest the exclusions
ensure all required edges to the initial placement except possibly
one. Its endpoint there and the one possible earlier neighbour in
the forest each miss \(o(k)\) positions in \(Q\). The \(s\) spare
places suffice.

Take any \(s\) unused vertices of \(Q\), now allowing the excluded
positions. An arm with ordinary parent can use all but at most \(m\)
of them for its midpoint. An arm with high parent can use any of them
for its tip, since parent and tip have at least \(0.98|Y|\) common
neighbours in \(Y\). Hall's condition holds. Any nonempty set of at
most \(s-m\) arms has enough choices from one list, and every larger
set contains an arm with high parent. After matching, choose the
required common neighbours successively as midpoints. Only \(o(k)\)
ordinary vertices were occupied before this step. All remaining leaves
have high parents and can be added greedily.

\smallskip\noindent
\emph{2. A matching from ordinary vertices.}
Delete from \(U\) the \(O(E)\) vertices missing more than
\(|V|/200\) neighbours in \(V\), leaving \(R\). By averaging choose
\(Y_0\subseteq V\) of size at least \(3|V|/4\) whose vertices each
miss \(O(E)\) vertices of \(R\). Thus \(|Y_0|\ge k/4\) and each
vertex of \(R\) misses at most \(0.01|Y_0|\) vertices of \(Y_0\).
Call a vertex of \(R\) good if it misses at most \(cE\) neighbours
in each of \(R,Y_0\). For a sufficiently
large fixed \(c\), at least half of \(R\) is good.

Put \(d=(M-|R|)_+=O(E)\). Suppose there is a matching of size \(d\)
from \(Y_0\) to \(H\setminus R\), allowing the empty matching.
For each matched edge \(yf\) choose a distinct good neighbour \(x\)
of \(y\) in \(R\), and embed a special parent and its designated arm
along \(xyf\). Put \(\eta_B+2\) vertices of colour \(B\) and load zero
at unused vertices of \(Y_0\) adjacent to all the chosen \(x\).
There are enough by the identity for \(Z_B\), and only \(O(E^2)\)
positions are missed by any of the \(x\)'s. The zeros are distinct
from all pure midpoints.
For the remaining core avoid all nonneighbours in \(R\) of the fixed
parents and zeros, again \(O(E^2)=o(k)\) exclusions. The demand on
\(R\) is \(I-(\eta_B+2)-d=M-d\le |R|\), so the completion with
\((Q,Y)=(R,Y_0)\) gives a contradiction.

Hence \(d>0\). By K\H{o}nig's theorem a minimum vertex cover of this
bipartite graph consists of \(J\subseteq Y_0\) and
\(F_0\subseteq H\setminus R\) with \(|J|+|F_0|<d\). Set
\[
 C=R\cup F_0,\qquad Y=Y_0\setminus J,\qquad e=M-|C|.
\]
Then \(1\le e=O(E)\), \(|Y|\ge k/4\) and \(N_H(Y)\subseteq C\).
Every vertex of \(Y\) misses only \(O(E)\) vertices of \(C\), and
there are \(O(Ek)\) missing pairs inside \(C\). Moreover a maximum
matching pairs every vertex of \(F_0\) with a distinct vertex of \(Y\).
Indeed each matching edge meets the cover exactly once, and every
cover vertex is used.

\smallskip\noindent
\emph{3. Paths leaving \(C\).}
For \(L\subseteq C\) of size \(p=O(E)\) let \(Q=C\setminus L\).
Consider paths from \(Q\) to \(H\setminus C\) consisting of an edge
or two edges with an ordinary middle vertex. Such a middle vertex
lies outside \(Y\). Let \(j\) be the maximum number of vertex-disjoint
such paths. There is a cut of size \(j\) consisting of starts
\(U_1\subseteq Q\), middle vertices \(V_1\subseteq O\) and ends
\(F\subseteq H\setminus C\). This follows by applying the integral
flow theorem with unit vertex capacities to the three layers, allowing
also direct edges from the first to the last.

When \(j=O(E)\), put
\[
 t=|F|,\qquad W=Q\setminus U_1,\qquad Y_1=N_O(W)\setminus V_1.
\]
The high neighbours of \(W\) and of \(Y_1\) all lie in \(C\cup F\).
Every \(w\in W\) has at least \(k\) neighbours, all in
\((C\cup F\cup Y_1\cup V_1)\setminus\{w\}\). Put
\[
 \delta=|C|+t+|Y_1|+|V_1|-k-1\ge0 .
\]
Each \(w\) misses at most \(\delta\) vertices in the union of
\(C\cup F\) and \(Y_1\cup V_1\), apart from itself. Deleting \(W\)
and \(Y_1\) can lower the degree of a surviving high vertex only in
\(L\cup U_1\cup F\). Since \(h>3k\) the remainder is nonempty.
By minimality the change in the number of high vertices minus the
number of ordinary vertices is negative. It is at least
\[
 |Y_1|-|W|-2(p+|U_1|+t)
 =-\sigma+2e-p-j-2t+\delta .
\]
It follows that
\begin{equation}\label{anchor:cut}
 \delta\le \sigma-2e+p+j+2t-1=O(E).
\end{equation}
Every vertex of \(Y\) meets \(W\) since it misses only \(O(E)\)
vertices of \(C\). In fact \(Y\subseteq Y_1\). No member of \(Y\) lies on a path
to \(H\setminus C\) as an intermediate vertex, so a minimum cut
does not use one in \(V_1\).

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.92cm,y=1cm,font=\small,
 bank/.style={draw=ink,rounded corners=2pt},arm/.style={teal,very thick,line cap=round},
 v/.style={circle,fill=ink,inner sep=1.6pt}]
\draw[bank,thick] (0,2) rectangle (8.4,3.1) (1.7,0) rectangle (7,1.1);
\draw[ink] (1.7,2)--+(0,1.1) (7,2)--+(0,1.1);
\draw[bank] (9.2,2) rectangle (10.9,3.1) (11.9,2) rectangle (15.4,3.1)
 (8.4,0) rectangle (10.1,1.1) (11.9,0) rectangle (15.4,1.1);
\draw[ink,decorate,decoration={brace,amplitude=4pt}] (1.76,3.2)--(8.34,3.2)
 node[midway,above=4pt,text=black]{$Q$};
\draw[bank,fill=ink!7] (1.85,.15) rectangle (4.85,.90);
\foreach \x/\y/\t in {-.33/2.55/C,.4/2.81/L,4.55/2.82/W,7.45/2.50/U_1,9.56/2.8/F,
 2.29/.52/Y,6.63/.35/Y_1,9.25/.55/V_1,13.86/2.78/H\setminus(C\cup F),
 13.86/.32/O\setminus(Y_1\cup V_1)} \node at (\x,\y){$\t$};
\draw[ink!72,semithick] (6.72,2.15)--(9.22,.90)--(12.26,2.15)
 (8.08,2.82)to[out=33,in=147](12.3,2.82);
\foreach \x/\y in {6.72/2.15,9.22/.90,12.26/2.15,8.08/2.82,12.3/2.82}
   \node[v,fill=ink!72] at (\x,\y) {};
\draw[arm] (3.1,2.39)--(3.64,.5)--(1.1,2.39) (6.1,2.39)--(5.6,.5)--(10,2.39);
\draw[arm,densely dashed] (10,2.39)--(12.32,.77)--(13.32,2.28);
\foreach \x/\y/\p/\t in {3.1/2.39/right/x_f,3.64/.5/right/y_f,1.1/2.39/left/f,
 6.1/2.39/left/x_{f'},5.6/.5/right/{},10/2.39/above right/f',12.32/.77/left/{},13.32/2.28/right/{}}
 \node[v,label={[inner sep=1pt]\p:$\t$}] at (\x,\y){};
\end{tikzpicture}
\caption{The cut in the case $j<e$. High vertices are above and ordinary
vertices below. Here $Q=W\cup U_1$. The grey paths meet $U_1$ or $V_1$. The solid paths
reserve arms to $f\in L$ and $f'\in F$. To use $f'$ for a new parent,
cancel the second reservation, keep $x_{f'}$ in place and use the
dashed path for the new arm.}
\label{fig:cut}
\end{figure}
\emph{First choice of \(L\).} Take for \(L\) the vertices of \(C\) missing more than
\(|Y|/100\) neighbours in \(Y\). There are \(O(E)\) by averaging.
If \(j\ge2e\), keep \(2e\) disjoint paths and omit the second choice.
Otherwise
\eqref{anchor:cut} shows that every vertex of \(W\) misses only
\(O(E)\) neighbours in \(Y\).

\emph{Second choice of \(L\), only if \(j<2e\).} Redefine \(L\) to consist
of the vertices of \(C\) missing more than \(|Y|/(100e)\) neighbours
in \(Y\). Since \(e=O(E)\) and \(E^2=o(k)\), the old \(W\) is
contained in the new \(Q\). Thus the new \(L\) lies in the old
\(L\cup U_1\) and still \(p=O(E)\). Since \(Q\) only shrinks, the new \(j\) cannot increase.
Recompute the cut and use \eqref{anchor:cut} with the new sets.
If \(j\ge e\), keep
\(e\) disjoint paths. If \(j<e\), keep just the \(t\) paths ending
in \(F\) from a maximum family. As for the matching above, each cut
vertex occurs once and each path contains just one cut vertex. In
particular the \(t\) starts belong to \(W\).

In all cases choose disjoint paths \(x_f y_f f\) for \(f\in L\),
with \(y_f\in Y\) and \(x_f\) good in \(R\cap Q\), avoiding the
retained starts and, when \(j<e\), \(U_1\). For \(f\in F_0\) use the
distinct matched \(y_f\) found above. For \(f\in R\) choose fresh
neighbours in \(Y\) greedily, since \(f\) misses at most
\(0.01|Y_0|\) vertices of \(Y_0\) and \(|J|=O(E)\). Each \(y_f\) sees all but \(O(E)\)
vertices of \(R\), so the starts can be chosen last. Put a special
parent at each \(x_f\), reserving the path for its designated arm.
The union of their sets of nonneighbours in \(C\) and \(Y\) has size
\(O(E^2)\). At this point only the starts \(x_f\) are occupied
on these paths.

Both cases must fit the demand into \(|Q|=M-e-p\) positions.
Each reserved path saves one place in \(Q\) for a midpoint.
When \(j<e\) we may need a further saving. Reusing an end for a
new parent returns the old midpoint to the core, but moves the new
parent and its midpoint outside \(Q\), saving one more place.
As in step~1, choose all special parents before setting aside the
\(s\) arms. We assign the additional parents to starts in step~4
or to ends in step~5 as we embed the forest.

\smallskip\noindent
\emph{4. Using the paths when \(j\ge e\).}
Use all \(p\) reserved paths to \(L\). We shall put \(e\) further
special parents at starts of retained paths leaving \(C\). Each of
their designated arms can then be embedded without using another
vertex of \(Q\). On a one-edge path we put the midpoint at the high
end and defer its leaf. On a two-edge path we place both midpoint
and leaf.

A start may have few neighbours in \(Q\), so we put all the other
core neighbours of these parents, except pure midpoints, in \(Y\).
Let \(B_1\) be the union of these neighbours in \(N\), all of colour
\(B\). In addition put \(s_B\) zeros of colour \(B\) outside \(B_1\)
in \(Y\), where
\[
 g=\sum_{v\in B_1}(\ell_v-1),\qquad
 s_B=(\eta_B+2+g)_+.
\]
If \(z_1\) zeros belong to \(B_1\), then \(g\le X_B-z_1\),
so \(s_B\le Z_B-z_1\). There are at most \(eD\) vertices in \(B_1\)
and they have at most \(eD+X\) original leaves in total.

We must allow for a vertex of \(B_1\) shared by many of the \(e\)
parents. At least \(0.98|Y|\) vertices of \(Y\) see at least \(e\)
retained starts. Indeed if there are \(2e\) starts the number of
missing pairs is at most \(0.02e|Y|\). If there are just \(e\)
starts they together miss at most \(|Y|/100\) vertices. Use only
these eligible ordinary vertices, excluding used positions and all
nonneighbours of any \(x_f\).

Remove from \(N\) the parents placed at the \(x_f\)'s and their
designated midpoints, and the \(e\) new parents and all their pure
midpoints. Close \(B_1\) and the additional zeros in the resulting
forest, obtaining \(K\) of order \(O(ED+E)=o(k)\). Neither starting
set contains a pure midpoint. Reinsert the \(e\)
new parents with their edges to \(K\), all ending in \(B_1\).
Embed this forest parent first. For each new parent choose an unused
start, adjacent to its earlier neighbour if present. That neighbour
has at least \(e\) choices and fewer than \(e\) starts have been used.
For \(B_1\) and the additional zeros use the eligible ordinary
vertices. An earlier neighbour in \(Q\), even a retained start,
rules out at most \(0.01|Y|\) of them. Thus a shared neighbour
is placed just once, before or after any given new parent.

Use \(Q\) for the other vertices of \(K\), avoiding the retained
starts, all nonneighbours of the \(x_f\)'s and vertices missing more
than \(\sqrt{Ek}\) neighbours in \(Q\). These exclusions cost \(o(k)\).
Any earlier neighbour in \(K\) rules out only \(o(k)\) further
positions. This construction tests every required edge to a fixed
parent, even when several share a neighbour.

Use the paths of the chosen starts and release the rest. Place the
original leaves of \(B_1\) at unused high neighbours in \(Q\).
Embed the remaining pure arms of the \(e\) parents one by one, on
one- or two-edge paths to unused high vertices, avoiding all previous
images. If this failed at a parent, all its high neighbours would be
used, leaving \(k-o(k)\) unused ordinary neighbours with their entire
high neighbourhood among \(o(k)\) used vertices. This contradicts
\(|D'|<2|N_H(D')|\) for nonempty \(D'\subseteq O\). Here even
the total number of these arms is at most \(eD=o(k)\).

Each such arm uses at most one position in \(Q\). Moving \(B_1\) to
\(Y\) and placing its leaves changes the demand by \(g\), so the
total demand on \(Q\) is at most
\[
 I+g-s_B-p-e\le M-p-e=|Q|.
\]
Every remaining core vertex has at most one neighbour in \(K\).
All edges at the \(e\) new parents in the core have been embedded.
For edges to the \(x_f\)'s restrict the remaining core to common
neighbours of these starts, losing \(O(E^2)\) positions.
The common completion now gives the required embedding.

\smallskip\noindent
\emph{5. Reassigning ends when \(j<e\).}
Figure~\ref{fig:cut} shows the two ways we shall use a reserved end.
Use the cut from the second choice of \(L\). For \(f\in F\) write \(x_f\) for
the start of the retained path to \(f\). Put a further special parent at each such
start and reserve this path for its designated arm. Thus each vertex
of \(L\cup F\) is reserved but still unoccupied. All \(p+t\) starts
belong to \(W\) and each misses only \(O(E)\) vertices in \(C\) by
\eqref{anchor:cut}.

Put \(\eta_A+1\) zeros of colour \(A\) in distinct unused positions
in \(Y\), avoiding the reserved paths. The \(p+t\) paths would leave
a demand of \(I-(\eta_A+1)-p-t\) on \(Q\). Subtracting \(|Q|\)
gives \(e-\sigma+1-t\), so the required saving is
\[
 q=(e-\sigma+1-t)_+ .
\]
To save one further place at an end \(f\), keep the special parent at
\(x_f\) but release its path, returning its designated midpoint to the
unembedded core. Put a new special parent at \(f\) and give it an arm
ending outside \(C\cup F\). This saves two places at the cost of one.
We show that this is possible at \(q\) distinct ends.

Suppose \(q>0\). Each vertex in \(W\) has at least
\[
 p+t-\delta\ \ge\ q+e-j\ \ge\ q+1
\]
neighbours in \(L\cup F\) by \eqref{anchor:cut}. Let \(W'\) consist of
unused vertices of \(W\) adjacent to all the starts \(x_f\) and all
the placed zeros. This removes only \(O(E^2)\) vertices. We need to place up to
\(D\) core neighbours at each selected end. In the bipartite graph
between \(W'\) and \(L\cup F\), whenever a nonempty set
\(J'\) of ends has fewer than \(D|J'|\) current neighbours, delete
these ends and all their current neighbours. The total loss on the
\(W'\) side is at most \(D(p+t)=o(k)\). Write \(W''\) for the surviving
subset of \(W'\). It has linear size, and each of its vertices retains
all its original end neighbours. Thus at least \(q+1\) ends survive.
By Hall's theorem,
applied with \(D\) copies of each remaining end, we can reserve \(D\)
neighbours for each, with the reserved sets pairwise disjoint.

Take the \(q\) new special parents chosen before the reserve of
step~1. Let \(B_2\) be the union of all
their core neighbours except their designated midpoints, including
their other pure midpoints. From the core remove the placed zeros,
the \(p+t\) previous parents, the \(q\) new parents and the designated
midpoints of all these parents. None of the removed vertices belongs
to \(B_2\). Close \(B_2\) in this forest, obtaining \(K\) of order at
most \(2qD=o(k)\). The only pure midpoints in \(K\) belong to these
new parents. Add back the \(q\) new parents and their edges
to \(B_2\).

Embed the resulting forest parent first. For a new parent choose
a surviving end \(f\) not yet assigned to another new parent,
adjacent to its earlier neighbour if present. There are at least
\(q+1\) choices before accounting for the other new parents.
Immediately cancel the old path to \(f\). The parent at \(x_f\)
stays fixed, any reserved middle position is freed, and the designated
midpoint of that parent's arm returns to the remaining core forest.

When the new parent precedes a neighbour, place that child in one
of the \(D\) positions reserved for \(f\) by Hall's theorem. All
other vertices of \(K\) use unreserved positions in \(W''\).
There are linearly many since \(D(p+t)=o(k)\), and an earlier
neighbour in \(W''\) misses only \(O(E)\) of them. Even a child
in a reserved position retains its \(q+1\) end choices for a
subsequent new parent. Every vertex placed in \(W''\) sees the
earlier starts and zeros. The new parents themselves have the
same colour as these fixed vertices.

Release unused reservations in \(W''\) and use all uncancelled
paths for their designated arms. We must still place an arm at each chosen \(f\),
ending at a high vertex outside \(C\cup F\). Each \(f\) misses at
least \(|Y|/(100e)\) vertices of \(Y\), by the definition of \(L\)
or because \(f\in F\) has no neighbour there.

Proceed successively and let \(B'\) be the previously used high
ends outside \(C\cup F\). If there is no fresh high neighbour there,
then \(d_O(f)\ge k-|C|-t-|B'|\). Since \(Y\subseteq Y_1\cup V_1\),
\[
 \begin{aligned}
 |N_O(f)\setminus(Y_1\cup V_1)|
 &\ge k-|C|-t-|B'|-|Y_1|-|V_1|+|Y|/(100e)\\
 &= |Y|/(100e)-|B'|-\delta-1.
 \end{aligned}
\]
Excluding all used or reserved ordinary positions costs
only \(O(E)\) more, since the forest just embedded used high vertices
only. The remaining set has size \(\Omega(k/E)\). It has no neighbour
in the original \(W=Q\setminus U_1\), since it avoids
\(Y_1\cup V_1\). Unless a two-edge path is available, its high neighbourhood
is contained in \(L\cup U_1\cup F\cup B'\), of size \(O(E)\).
This contradicts the same expansion inequality since \(E^2=o(k)\).

If \(q=0\), simply use all the reserved paths and take \(K\) empty.
Each of the \(p+t-q\) paths used saves one position. Each new parent
and its designated arm lie wholly outside \(Q\), saving two.
Thus the demand on \(Q\), including the returned midpoints,
is at most
\[
 I-(\eta_A+1)-(p+t-q)-2q\le M-e-p=|Q|.
\]
For the remaining core forest use \(W\), restricting to common
neighbours of the starts and zeros. This excludes only
\(|U_1|+O(E^2)=o(k)\) positions of \(Q\). Each
returned midpoint has just its already placed parent to meet.
All core edges at new parents have been embedded and each remaining
vertex has at most one neighbour in \(K\). At the matching step we release \(U_1\) and all other
avoided positions, so every unused vertex of \(Q\) is again available.
This final contradiction proves the lemma.
\end{proof}
\section{The diameter of the core}\label{sec:diam}

A long path in the core would let us divide it into two trees and
embed them in different parts of the host. All auxiliary parameters in this section are local.
We need a short path
between these parts. We find one by examining the vertices just
outside the neighbourhood of a high vertex.

\begin{lemma}\label{lem:diam}
Consider a sequence of minimal median hosts omitting $T$, with
$k\to\infty$, $\eta_A,\eta_B\ge0$ and $E^2=o(k)$.
Let $P$ count all pure arms and $r$ their distinct parents. If
$P\ge\alpha k$ for some fixed $\alpha>0$, $r=O(E)$ and $X=O(E)$,
then $\diam(N)=O(E)$.
\end{lemma}

\begin{proof}
Suppose on a subsequence that $\diam(N)/E\to\infty$.
As $2P\le k$, we have $\alpha\le1/2$. Fix $0<\delta<\alpha/1000$
and put $t=\lfloor\alpha k/8\rfloor$.
Let $G'$ be obtained from $G$ by removing the ordinary vertices
with fewer than 50 neighbours. We use $G'$ to find paths, and $G$
for all degree counts and embeddings.

\smallskip
\noindent\emph{1. Neighbourhoods centred at high vertices.}
Write $V_x=N_O(x)$ and recall $U_x=N_H[x]$ and $A_y=N_H(y)$
for $x\in H$, $y\in O$. With $m(y)$ the number of missing unordered
pairs inside $A_y$, put
\[
 q_x=\bigl||U_x|-k/2\bigr|+\bigl||V_x|-k/2\bigr|
   +\frac1k\sum_{y\in V_x}
      \left(|U_x\triangle A_y|+\frac{m(y)}k\right).
\]
The averaging calculation in Lemma~\ref{lem:moments} at load one gives
$\sum_{x\in H}q_x=O(Eh)$. Call $x$ regular if $q_x\le\delta^2 k/10$.
All but $O_\delta(Eh/k)$ high vertices are regular. For a fixed
sufficiently large $K$, at least $h/2$ have $q_x\le KE$. We call these
vertices centres. Every centre is regular for large $k$.

For regular $x$ we have
\begin{equation}\label{eq:diam-holes}
 \sum_{z\in U_x}\bigl(|U_x\setminus U_z|+|V_x\setminus V_z|\bigr)
 \le 7kq_x .
\end{equation}
Indeed the second sum is at most $kq_x$. Since $|V_x|\ge k/3$, some
$y\in V_x$ has $|U_x\triangle A_y|+m(y)/k\le3q_x$.
At most $m(y)+k|U_x\setminus A_y|$ unordered pairs are missing
inside $U_x$, and the first sum counts them twice.
Let $R_x$ consist of the $z\in U_x$ for which the summand
in \eqref{eq:diam-holes} is at most $\delta k$. Thus $x\in R_x$,
$|U_x\setminus R_x|\le7q_x/\delta$, and
\begin{equation}\label{eq:diam-min}
 d_{R_x}(z)\ge k/2-3\delta k,\qquad
 d_{V_x}(z)\ge k/2-2\delta k\qquad(z\in R_x).
\end{equation}
In particular $|R_x|=I+O(E)$ for centres.

\smallskip
\noindent\emph{2. Using a short path.}
We shall count disjoint balls of radius six. From a centre we need
two steps to reach a set of high vertices, up to two more to reach
a high vertex outside that set, and two to count its ordinary
neighbours and their high neighbours. This explains the distance
bound in the following claim.

\begin{claim}\label{claim:diam-distance}
If $x$ is a centre, $w$ is regular and $R_x\cap R_w=\varnothing$,
then $\dist_{G'}(R_x,R_w)>12$.
\end{claim}

\begin{proof}[Proof of the claim]
To see what the tree can contribute to such a path, delete all pure
midpoints from $N$. Each remaining terminal has lost a pure midpoint
or was already a terminal of load at least two. Thus there are at
most $r+X$ terminals and hence $O(E)$ vertices of degree at least
three. In $N$ itself all additional vertices of degree at least three
are pure parents. At most $X$ vertices have load above one.
Consequently the middle half of a diameter path in $N$ contains
13 consecutive vertices of degree two in $N$ and load at most one.
Indeed $O(E)$ exceptions can split it into only $O(E)$ intervals.

Suppose a shortest path between the sets in $G'$ has length
$j\le12$. Its interior avoids both sets. Map a $j$-edge segment of
these 13 vertices onto it.
Delete the $j$ edges of this segment and its $j-1$ internal vertices
from $N$. The two components containing its ends have orders
$n_1\ge n_2$ with
\[
 n_1+n_2=I-j+1,\qquad n_2/E\to\infty,
\]
since each contains one of the two diameter tails. Orient the segment so
the larger component starts in $R_x$. At each ordinary image on the
path place its possible leaf on a fresh high neighbour. At most 13 path
vertices and 11 such leaves exclude fewer than 50 choices.
Grow the smaller component inside $R_w$ from its prescribed end,
avoiding all other occupied vertices. This is possible by \eqref{eq:diam-min}
since $n_2\le I/2$.

The path interior and the smaller component avoid $R_x$. At most
11 auxiliary leaves use positions there. As $|R_x|=I+O(E)$ and
$n_2/E\to\infty$, we have $n_1+11\le I-n_2+11\le |R_x|$.
If $n_2\ge\alpha k/4$,
then $n_1\le I-\alpha k/4$ and the same greedy argument works in
$R_x$. Otherwise the larger component contains at least
$P-n_2$ pure midpoints with their parents, since the segment
has no terminal and its interior has no other core neighbour.
Set aside $t$ of these midpoints. The rest fits greedily in $R_x$
since $n_1-t+11\le I-t+11<k/2-3\delta k$ for large $k$. Choose $t$ distinct unused vertices of $R_x$
as the leaf tips of the deferred arms, possible by the bound on
$n_1+11$. By definition of $R_x$ the images of the parent and tip
each miss at most $\delta k$ vertices of $V_x$. Thus they have at
least $|V_x|-2\delta k\ge k/2-3\delta k$ common neighbours there.
Choose distinct unused ones for the $t$ midpoints, avoiding the
path. In both cases all remaining leaves have high parents, so
adding them greedily gives the forbidden copy of $T$.
\end{proof}

\smallskip
\noindent\emph{3. How far the ordinary neighbours can reach.}
Fix a centre $x$ and write $U=U_x$, $V=V_x$.
We shall find $C\supseteq U$ in $H$ and $Y\subseteq V$ such that
\begin{equation}\label{eq:diam-support}
 |C|<(k+1)/2,\qquad |V\setminus Y|=O(E),\qquad N_H(Y)\subseteq C.
\end{equation}
Choose a parent $u$ with at least $P/r$ pure arms. Since
$E^2=o(k)$, this number divided by $E$ tends to infinity.
Put $s=\lceil(E+2)/2\rceil$ and $M=I-s$. There are $s$ independent
vertices of load zero distinct from $u$. Indeed, even after excluding
$u$ there remain at least $Z_A+Z_B-1\ge E+2$ zeros, so one colour
supplies $s$ of them.

Let $\nu$ be the maximum matching size between $V$ and $H\setminus U$.
We claim that $|U|+\nu\le M-1$. Otherwise map $u$ to $x$ and use
$d=(M-|U|)_+=O(E)$ matched edges to place $d$ of its pure arms,
with ordinary midpoints and high tips outside $U$. By
\eqref{eq:diam-holes}, for a sufficiently large fixed $L$, fewer
than $t/4$ vertices in each of $U,V$ miss more than $LE$ vertices
of $U$, counting a vertex itself as present. Place the $s$ vertices
of load zero at distinct unused vertices of $V$ passing this test.
Their combined omissions in $U$ have size $O(E^2)=o(k)$.

Defer $t$ other pure midpoints, including more than $LE$ at $u$.
This is possible since $P-d\ge t$ and $(P/r-d)/E\to\infty$.
Embed the rest of $N$ in $U$ using vertices passing the test and
avoiding the combined omissions. The demand, including $x$, is
$M-d-t\le |U|-t$. The fixed ordinary vertices of load zero are
independent, and $x$ sees all of them. Root the remaining forest
at $u$ in its component and arbitrarily elsewhere. In parent-first
order at most one earlier high neighbour must be met, which excludes
at most $LE$ choices. Thus the slack suffices.
Choose $t$ unused vertices of the full set $U$ for the deferred
midpoints. First place those whose parent is not $u$. Such a parent
may be a zero with an ordinary image. Its image passed the same test
against $U$ as the high images, so in either case at most $LE$
choices are missing. More than $LE$ positions are still to be used
at $u$, and they are all neighbours of $x$.
Restoring the remaining leaves gives the required contradiction.

Take a vertex cover of size $\nu$ by K\H{o}nig's theorem. Remove
its ordinary vertices and those of degree below 50 from $V$ to
obtain $Y$. Only $O(E)$ vertices are removed, since $\nu=O(E)$
and each vertex of degree below 50 misses at least $k/3$ vertices
of $U$. Set $C=U\cup N_H(Y)$. Its new vertices belong to the cover,
so $|C|\le M-1$ and $k+1-2|C|\ge2s-E-1\ge1$.
This proves \eqref{eq:diam-support}. Every vertex of $C$ is within
distance two of $x$ in $G'$. Moreover
\begin{equation}\label{eq:diam-out}
 e(C,O\setminus Y)=O(Ek).
\end{equation}
Indeed $|V|>0$, so $|U|+|V|=k+1$. A vertex $z\in U$ touching $O$ has
degree $k$, so $|U_z|+|V_z|=k+1$ as well. Its neighbours in $O\setminus Y$ number at most
$|V\setminus Y|+|U\setminus U_z|+|V\setminus V_z|$.
Sum \eqref{eq:diam-holes} and add at most $k$ per vertex of
$C\setminus U$.

\smallskip
\noindent\emph{4. Counting disjoint balls.}
Choose a maximal family of centres with pairwise disjoint sets $R_x$.
For a chosen centre $x$ and any centre $w$ with
$z\in R_x\cap R_w$, we have $d_{V_x}(z)\ge k/2-2\delta k>0$
by \eqref{eq:diam-min}. Thus $z$ meets $O$ and has degree exactly
$k$ by minimality. Hence $d_H(z)\le k/2+2\delta k$.
The intersection $R_x\cap R_w$ therefore contains at least $k/3$ neighbours of
$z$. Since $R_w\subseteq N_H[w]$, each $w$ meeting $R_x$ this way
contributes at least $k/3$ pairs to
$\{(z',w):z'\in R_x,\ w\in N_H[z']\}$. There are $O(k^2)$ such pairs.
Maximality thus gives $\Omega(h/k)$ chosen centres.

Their closed balls of radius six in $G'$ are disjoint by
Claim~\ref{claim:diam-distance}, since each centre belongs to its
own set. Fix one such ball $D$ about $x$, with $C,Y$ as
above. Every high $w\in D\setminus C$ fails to be regular.
Indeed $V_w\cap Y=\varnothing$. If $w$ were regular, a vertex
in $R_x\cap R_w$ would have at least $k/2-3\delta k$ high neighbours
and at least $k/2-2\delta k-O(E)$ neighbours in each of $Y,V_w$,
exceeding its degree $k$. Thus the sets would be disjoint at distance
at most six, contradicting Claim~\ref{claim:diam-distance}.

For each ball consider the three quantities
\[
 |(H\cap D)\setminus C|,\qquad
 |\{y\in O\cap D:d_H(y)<k/4\}|,\qquad
 e(H\cap D,V(G)\setminus V(G')) .
\]
Summed over all balls, the first is $O_\delta(Eh/k)$ by the bound
on irregular vertices and disjointness. Each of the others totals
$O(Eh/k)$ by Lemma~\ref{lem:profile}, as each removed vertex
contributes fewer than 50 edges. Thus some ball has sum
$O_\delta(E)=o(k)$.

There must be a high vertex $f\notin C$ within distance four of
this centre in $G'$. Otherwise, since $C$ lies within distance two,
no edge of $G[H]$ leaves $C$ and every ordinary neighbour of $C$ in $G'$
has all its neighbours in $C$.
By the third count some vertex in $R_x$ has all its neighbours in
$G'$. It has at least $k+1-|C|$ ordinary neighbours. Deleting from
$G$ the set $C$ and all ordinary vertices $y$ with $N_H(y)\subseteq C$
removes more ordinary than high vertices by \eqref{eq:diam-support},
and no remaining high
vertex loses a neighbour. Since $h>|C|$ this contradicts minimality.

All high neighbours of $f$ lie within distance five, so at most
$|C|+o(k)$ neighbours of $f$ are high by the first count. Thus $f$ has at least
$k/2-o(k)$ ordinary neighbours in $G'$ of degree at least $k/4$,
by the second and third counts. None belongs to $Y$. These ordinary
vertices lie within distance five, and their neighbours within
distance six. Each therefore sends at least $k/4-o(k)$ edges to $C$.
This gives $\Omega(k^2)$ edges from $C$ to $O\setminus Y$,
contradicting \eqref{eq:diam-out}.
\end{proof}
\section{Proof of the leaf bound}

\begin{proof}[Proof of Theorem~\ref{thm:leaf}]
If the theorem fails, choose successively larger $k$ and minimal hosts
missing trees with $E\le\sqrt{k}/j$ at step $j$. Lemma~\ref{lem:profile}
gives $\eta_A,\eta_B\ge0$, so $E\ge1$ and $E^2=o(k)$.
Passing to a subsequence we may suppose $\ell(N)/k$ converges.
Its limit is positive by Lemma~\ref{lem:low}.
By Lemma~\ref{lem:high}, $X=O(E)$ and the number $P$ of all pure
arms is at least $\alpha k$ for some fixed $\alpha>0$.
Lemmas~\ref{lem:anchor} and~\ref{lem:diam} give $r=O(E)$ distinct
parents and $\diam(N)=O(E)$.

Delete the $P$ midpoints from $N$. Every remaining terminal
either was a terminal of load at least two or has lost a neighbour
and hence is an arm parent. There are at most $X+r$ such vertices.
The paths from a fixed root to these terminals cover the remaining
tree, whence
\[
 I-P\le1+(X+r)\diam(N),\qquad
 S=2(I-P)-E-3=O(E^2)=o(k).
\]
Theorem~\ref{thm:arm} now gives a contradiction.
\end{proof}

\section{How far below half?}
We ask about two intermediate cases of the full conjecture.
Does Theorem~\ref{thm:leaf} hold with \emph{any} fixed coefficient of
$\sqrt k$, allowing $k_0$ to depend on it? The estimates in Sections~\ref{sec:anchor} and~\ref{sec:diam}
use $E^2=o(k)$. Even if their conclusions persisted at the new scale,
the last counting step would need more information.

Join two centres. In the core give each centre $m^2$ pendant neighbours
and $m$ further paths of length $m$. Attach one original leaf to each
core vertex except the first vertex after the centre on each long path.
For $m\ge3$ we get
\[
 k=8m^2-2m+3,\quad E=2m-3,\quad X=0,\quad
 r=2m+2,\quad \diam(N)=2m+1 .
\]
Yet $S=4m^2-6m+4$ even after selecting every pure arm. The counts
alone thus allow a linear remainder when $E/\sqrt k\to 1/\sqrt 2$.
Still, the two colour classes have equal size and $P=2m^2+2m\ge k/4$.
For large $m$, Proposition~\ref{deviation:prop} with $\alpha=1/4$ implies
that any median host omitting this tree has at least $h/(5k)$ vertices
with more than $(1/2+\eps)k$ neighbours in $H$, where
$\eps=1/(64\cdot10^6)$.

A stronger goal is to replace $a-2$ in Theorem~\ref{thm:colour} by
$a-\delta k$ for some fixed $\delta>0$ and all large $k$.
Since $a\le(k+1)/2$, this would settle the first question for
every fixed coefficient. It would also give containment whenever
$3a\le(1+\delta)k+2$.
\appendix
\section{A larger retained tree when one parent carries many arms}
\label{sec:dominant}

In both appendices we may again select any subset of the pure arms.
If one parent carries many of the selected arms, we can leave its
midpoints until last. The other parents then need fewer high neighbours.
The cost of imposing degree conditions on these parents will depend
on the order of the subtree joining them, which may be much smaller
than the retained tree.

\begin{proposition}\label{prop:dominant}
Let $T$ be a tree with $k\ge 10^6$ edges and $\eta_A,\eta_B\ge0$.
Select $P$ pure arms, of which at most $P/2$ have parent in $B$.
Let $d$ be the order of the minimal subtree joining all selected parents,
with $d=1$ for a single parent. Suppose some $u\in A$ is the parent
of $p$ of the selected arms and
\[
 S=k+1-2P\le 10^{-4}k,\qquad p\ge 10^4(E+d).
\]
Then every median host for $k$ contains $T$.
\end{proposition}

For example, take a path of even length $m\ge42$ and attach $12\,000m$
two-edge arms to one endpoint $u\in A$. Select just those arms. Then
$k=24\,001m$, $S=m+1$, $d=1$ and $p=P=12\,000m$. The nonleaves
on the path split evenly between the colours. The added midpoints
and the parent of the last leaf on the path are all in $B$, giving
$\eta_A=m/2-2$, $\eta_B=m/2-3$ and $E=m-4$. Thus the proposition
applies. The only further pure arm is at the far end of the path.
Even selecting it leaves $S=m-1>10^{-5}k$, outside the hypothesis
of Theorem~\ref{thm:arm}.

\begin{proof}
Choose a counterexample $G$ of minimum order and then with the fewest
edges. Use the notation of Section~\ref{sec:flow} for these selected arms.
The subtree $F$ of order $d$ in the statement lies in $J$, since $J$
is connected and contains every selected parent.
In particular $1\le d\le S$, $p\le P\le k/2$ and $E+d\le k/20\,000$.
Put
\[
 q=P-p,\qquad L=\max\{I-p,\lceil k/3\rceil\}.
\]
Recall that $\tau=I-3-\eta_B$, $\rho=I-3-\eta_A$ and $\tau+\rho=k-1$.
Since $2I=k+E+4$ and $\eta_A+\eta_B=E-1$, we have
\begin{equation}\label{eq:dominant-gap}
 0.49k\le \tau,\rho\le 0.51k,\qquad
 \min\{\tau,\rho\}-L\ge p/5 .
\end{equation}
Indeed, the gap is at least $p-E-2$ if $L=I-p$, and at least
$k/6-E/2-1$ otherwise.

\emph{Three placements.}
First place $F$, with $u$ at a chosen vertex, in a subgraph of minimum
degree at least $d$. Extend to the body in a containing subgraph of
minimum degree at least $S$. Both steps are greedy, since at each
step the next vertex has one earlier neighbour. We use the following
three placements, with $w$ the number of high vertices in the body
as in \eqref{eq:flow-body}. All degree requirements refer to $G$.

\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:dominant-H} In $G[H]$ place $J$, requiring $d_H\ge L$
at the images of all selected parents in $A$ and $d_H\ge I-1$ at the image of $u$.
Then $w=I-P$ and $w+q=I-p$.
\item\label{it:dominant-OH} In $G[H,O]$ send $A$ to $O$ and $B$ to $H$. Require $d_H\ge L$
at all ordinary images on $F$ and $d_H\ge\rho+1$ at the image of $u$.
Then $w=w_O$ and $w+q=\rho+1-p\le L$.
\item\label{it:dominant-HO} In $G[H,O]$ send $A$ to $H$ and $B$ to $O$. Require $d_H\ge L$
at all images on $F$ and $d_H\ge\tau$ at the image of $u$.
Then $w=w_H$ and $w+q=\tau+1-p\le L$.
\end{enumerate}
Consider the $q$ selected arms away from $u$. Since $w+q\le L$,
any of their parents whose images have $d_H<w+q$ belong to $B$
and have high images. Their total quota is at most $P_B$, so
Lemma~\ref{lem:pay} places these $q$ arms using exactly $q$ further
high vertices. At most $w+q-1$ high neighbours of the image of $u$
are now occupied in \ref{it:dominant-H} and \ref{it:dominant-HO},
since this image itself is high. In \ref{it:dominant-OH} the bound is
$w+q$. In all cases at least $p$ high neighbours remain available for
the last midpoints. Restoring the deferred leaves finishes the embedding.

\emph{Counting within the high vertices.}
For $V=H,O$ put
\[
 V_-=\{x\in V:d_H(x)<L\},\qquad V_0=\{x\in V:d_H(x)<k/4\}.
\]
Thus $V_0\subseteq V_-$. Put $H_+=\{x\in H:d_H(x)\ge I-1\}$,
disjoint from $H_-$. We claim that
\begin{equation}\label{eq:dominant-high}
 k|H_+|\le 50d|H_-|+20S|H_0|.
\end{equation}
When we successively delete vertices of current degree below $t$,
the set $W$ deleted meets at most $t|W|$ edges, counting each edge
at the first deletion of an endpoint. The original degree sum on
$W$ is therefore at most $2t|W|$.

In $G[H]$ delete below $S$, leaving $K$ and deleting $W_H$. Then
\[
 (k/4)(|W_H|-|H_0|)\le 2S|W_H|,\qquad |W_H|\le 2|H_0|.
\]
In $G[K\setminus H_-]$ delete below $d$, calling the deleted set $R$.
It contains $H_+\cap K$, since a surviving vertex there could receive
$u$ in \ref{it:dominant-H}, with $F$ in the survivor and $J$ in $K$. Counting high
neighbours of $R$ inside $K\setminus H_-$, in $H_-\cap K$ and in
$W_H$ gives
\[
 L|R|\le 2d|R|+k|H_-|+S|W_H|,\qquad |R|\le 4|H_-|.
\]

Deleting below $d$ also empties the bipartite graph between $H_+\cap K$
and $H_-\cap K$. Otherwise place $F$ with its $A$-vertices in the
first shore and its $B$-vertices in the second, then extend in $K$
by \ref{it:dominant-H}. Counting high neighbours of $H_+\cap K$ in the same three
parts as before, we now have
\[
\begin{aligned}
 (I-1)|H_+\cap K|
 &\le 2d|R|+d(|H_+\cap K|+|H_-|)+S|W_H|\\
 &\le 13d|H_-|+2S|H_0|.
\end{aligned}
\]
Also $(I-1)|H_+\cap W_H|\le 2S|W_H|$. Since $I-1\ge k/3$,
these inequalities prove \eqref{eq:dominant-high}.

\emph{Counting between the two classes.}
In $G[H,O]$ delete below $S$, writing $W$ for the deleted set.
Outside $H_+\cup O_0$ the degree in this graph is at least $k/4$,
since a high vertex outside $H_+$ has at least $k-I+2$ ordinary
neighbours. Thus
\begin{equation}\label{eq:dominant-W}
 |W|\le 2(|H_+|+|O_0|).
\end{equation}
Perform two rounds of deletions below $d$, each starting from the
same graph left by the deletions below $S$.
In the first omit $O_-$ before starting, and in the second omit
$O_-\cup H_-$. Let $D_1,D_2$ be the respective sets deleted after
these omissions. By \ref{it:dominant-OH} every surviving ordinary vertex in the
first graph has $d_H\le\rho$. By \ref{it:dominant-HO} every surviving high vertex
in the second has $d_H\le\tau-1$, hence $d_O\ge\rho+2$.

Each vertex in $H_-$ has degree exactly $k$, since it meets $O$.
Each vertex in $O_-$ has degree below $k$. Counting the original
crossing degrees on $D_i$ therefore gives
\[
 \frac{k}{4}(|D_i|-|H_+|)
 \le 2d|D_i|+k(|H_-|+|O_-|)+S|W|.
\]
Here $O_0$ was omitted in both graphs. Since $k/4-2d\ge k/5$,
\eqref{eq:dominant-W} yields
\begin{equation}\label{eq:dominant-D}
 |D_i|+|W|\le 30(|H_-|+|O_-|+|H_+|).
\end{equation}

On the ordinary side we have
\begin{equation}\label{eq:dominant-ordinary}
 \sum_{y\in O}d_H(y)
 \le \rho o-\frac{p}{10}|O_-|-\frac{k}{10}|O_0|+S|W|+d|D_1|.
\end{equation}
Indeed, \eqref{eq:dominant-gap} gives a shortfall from $\rho$ of
at least $p/5$ on $O_-$, and at least $0.24k\ge(p+k)/10$ on $O_0$.
Every ordinary vertex exceeding $\rho$ belongs to $W$ or $D_1$.
All its incident edges are counted by the two deletions, since the
first omission removed only ordinary vertices.

On the high side,
\begin{equation}\label{eq:dominant-lower}
 \sum_{x\in H}d_O(x)
 \ge (\rho+1)h+\frac p{10}|H_-|+\frac k{10}|H_0|
      -k|H_+|-E(|W|+|D_2|).
\end{equation}
On $H_-$ the excess above $\rho+1$ is at least $\tau-d_H(x)$,
giving both positive terms as before. The loss on $H_+$ is at most
$k$ per vertex. For any other high vertex the shortfall is at most
$\rho+1-(k-I+2)=E-\eta_A\le E$, and a positive shortfall requires
deletion in $W$ or $D_2$.

Both sums count the same edges. Using $h\ge o$ and then
\eqref{eq:dominant-W}--\eqref{eq:dominant-D}, we obtain
\[
\begin{aligned}
 &h+\tfrac p{10}(|H_-|+|O_-|)+\tfrac k{10}(|H_0|+|O_0|)\\
 &\quad\le k|H_+|+E(|W|+|D_2|)+S|W|+d|D_1|\\
 &\quad\le 2k|H_+|+30(E+d)(|H_-|+|O_-|)+2S|O_0|.
\end{aligned}
\]
The last line uses $30(E+d)+2S\le k$. By \eqref{eq:dominant-high}
it is at most
\[
 130(E+d)(|H_-|+|O_-|)+40S(|H_0|+|O_0|).
\]
This is impossible since $130(E+d)<p/10$, $40S<k/10$ and $h>0$.
\end{proof}
\section{Large degrees into the high set}\label{sec:deviation}

When only a positive fraction of the tree consists of pure arms, the
remaining core may have almost \(k/2\) vertices. We can still use the
cyclic order of Section~\ref{sec:cross} to show that a host missing the
tree must have a substantial upper tail of degrees into \(H\).

\begin{proposition}\label{deviation:prop}
Let \(T\) be a tree with \(k\) edges. Take \(0<\alpha\le 1/2\), \(\eps=\alpha^3/10^6\), \(k\ge10/\eps\) and
\(q=k/2\). Select \(P\ge\alpha k\) pure arms of \(T\), naming the colours
so that at least half have their parent in \(A\). Suppose
\[
 \max\{|I-q|,|\tau-q|,|\rho-q|\}\le\eps k/10.
\]
For any median host \(G\) put
\[
 f(v)=
 \begin{cases}
  (\tau-d_H(v))_+ & v\in H,\\
  (\rho+1-d_H(v))_+ & v\in O,
 \end{cases}
 \qquad F=\sum_{v\in V(G)} f(v).
\]
If \(G\) misses \(T\), then
\[
 V_*:=\sum_{v:\,d_H(v)>q+\eps k}\min\{k,d_H(v)-q\}
       \ge (h+F)/5.
\]
In particular, \(\max_v d_H(v)\le(1/2+\eps)k\) suffices for containment.
\end{proposition}

\begin{proof}
We work in the given host. At each high vertex with more than \(k\)
ordinary neighbours retain just \(k\) of those edges. This preserves
\(H,O\), can only decrease \(V_*\) and can only increase \(F\).
Hence we may assume all degrees across \((H,O)\) are at most \(k\).

\emph{Two placements.}
Write \(m\ge P/2\) for the number of selected arms with parent in \(A\)
and \(P_B=P-m\). Remove all \(P\) selected midpoints from \(N\) to form \(J\).
Since \(I>2\), this is a tree containing all selected parents. Its
colour sizes are
\[
 a'=I_A-P_B,\qquad b'=I_B-m,\qquad
 a'+b'=I-P\le q-0.99\alpha k .
\]
We embed the two colours of \(J\) in opposite parts of \((H,O)\), with
\(A\) in \(R\in\{H,O\}\). Each vertex of \(J\) then needs a fresh high
neighbour for each selected midpoint at it and, if placed in \(O\),
for each original leaf at it. Give each \(A\)-vertex weight equal to
its demand. Write \(m_R\) for the total weight and \(s_R\) for the
number of high vertices used by \(J\) plus the total demand at \(B\).
Thus
\[
\begin{array}{ccc}
 R&m_R&s_R\\ \midrule
 H&m&a'+P_B+M_B-m=\tau+1-m\\
 O&m+M_A-P_B&b'+P_B=\rho+1-m_O .
\end{array}
\]
Indeed, \(m\) of the leaves counted by \(M_B\) and \(P_B\) of those
counted by \(M_A\) are tips of selected arms. In particular
\(\alpha k/2\le m_R\le k\).

On the opposite side omit the set \(W\) of vertices with \(d_H<s_R\)
and call the rest \(Q\). As \(|\tau-\rho|\le\eps k/5\), every omitted
vertex has \(f\ge\alpha k/3\), so \(|W|\le3F/(\alpha k)\).
This choice lets us meet the demands at \(B\) greedily after placing
\(J\). Next meet the demands at \(A\) in decreasing order of the image
deficit \(f\). It suffices that for each such image of deficit \(j\),
at least \(j\) units of weight lie at images of strictly smaller deficit.
Indeed, before each choice at this image, at most \(s_R+m_R-j-1\)
high vertices are occupied. For \(R=H\) this is \(\tau-j\), including
the image itself, which has at least \(\tau-j\) high neighbours.
For \(R=O\) it is \(\rho-j\), against at least \(\rho+1-j\) high neighbours.
All leaves still missing have high parents and can be added greedily.

\emph{Degree deletions.}
Apply the cyclic walk giving~\eqref{eq:cross-order} in Section~\ref{sec:cross} to \(J\) with these
weights. Its length is at most \(2|J|\le k\), so the length divided by
\(m_R\) is at most \(2/\alpha\). The resulting nested subtrees
\(J_1,\ldots,J_{m_R+1}=J\) start at a single positive-weight vertex,
have weight at least \(j\) in \(J_j\) for \(j\le m_R\), and satisfy
\[
 |J_{i+1}|-1\le d_i:=\lfloor 2i/\alpha\rfloor
 \qquad(0\le i\le m_R).
\]
In \(G[R,Q]\), for \(i=m_R,\ldots,0\), first remove all remaining
vertices of \(R\) with \(f>i\). Then repeatedly delete vertices of
current degree below \(\min\{b',d_i\}\) on \(R\) or \(\min\{a',d_i\}\)
on \(Q\). Write \(K_i\) for the graph left at level \(i\).
If a vertex of \(R\) survives in \(K_0\), start there and extend
\(J_i\) to \(J_{i+1}\) in \(K_i\) for increasing \(i\ge1\).
Whenever a child is needed, fewer than its full colour count and
fewer than \(d_i\) vertices on its side are occupied, since the parent
is on the other side. Every positive image deficit \(j\) is at most
\(m_R\), and \(J_j\) was placed by level \(j-1\). This gives the
smaller deficits needed above. Hence every vertex of \(R\) with
\(f=0\) is deleted for low degree.

Let \(C_R\) count edges still present at these degree deletions,
including those of vertices with positive deficit on either side.
For \(1\le i\le m_R\), let \(r_i,s_i'\) count all removals on \(R,Q\)
respectively through level \(i\), and put
\(n_i=|\{v\in R:f(v)\ge i\}|\).
At most \(n_i\) removals were forced by deficit.
Measure cross degrees after capping, before omitting \(W\) or making
any level deletions. A vertex of cross degree below \(q-\alpha k/4\) contributes
at least \(\alpha k/4\) to \(V_*\) if high, by its total degree,
and at least \(\alpha k/5\) to \(F\) otherwise. Their number plus
\(|W|\) is thus at most \(N_0=10(F+V_*)/(\alpha k)\).

Sum these cross degrees over the removed vertices on the side with
more removals. This counts each edge at most once. Charge it at the
first removal of an endpoint, including the initial omission of \(W\).
Allowing for the low degrees just counted gives
\[
 (q-\alpha k/4)\max\{r_i,s_i'\}
 \le b'r_i+a's_i'+k n_i+kN_0.
\]
Since \(b'r_i+a's_i'\le(q-0.99\alpha k)\max\{r_i,s_i'\}\), we get
\(r_i+s_i'\le4(n_i+N_0)/\alpha\).
A degree deletion at level \(j\) costs at most \(2j/\alpha\) and
is counted at levels \(1,\ldots,j\). Since \(\sum_i n_i\le F\),
\[
 C_R\le\frac2\alpha\sum_{i=1}^{m_R}(r_i+s_i')
 \le\frac8{\alpha^2}(F+kN_0)
 \le\frac{100}{\alpha^3}(F+V_*).
\]

\emph{Counting the cross edges.}
On \(H\) compare \(d_O\) with the lower bound \(\rho+1+f\), and on
\(O\) compare \(d_H\) with the upper bound \(\rho+1/2-f/2\).
Both bounds hold at positive deficits by \(\tau+\rho=k-1\) and
integrality. At vertices with \(d_H>q+\eps k\) their total error is
at most \(2V_*\). Indeed the shortfall on \(H\) is at most
\(\min\{k,d_H-\tau\}\), and the excess on \(O\) is at most
\(d_H-\rho\le k\).

All other vertices with zero deficit have cross degree at least
\(k/3\) and error at most \(2\eps k\) each. In the run with such
vertices on \(R\), every incident cross edge is counted in \(C_R\)
or meets \(W\), since no vertex of \(Q\) is forced out by deficit.
Their total error on that side is at most \(6\eps(C_R+k|W|)\).
Comparing the two counts and using \(o\le h\) now gives
\[
 \frac{h+F}{2}
 \le 2V_*+12\eps\left(\frac{100}{\alpha^3}(F+V_*)+
                         \frac{3F}{\alpha}\right)
 \le 2V_*+0.002(F+V_*).
\]
Rearranging proves the proposition.
\end{proof}
\section*{AI statement}
GPT-6.3 Astra, Claude Opus 5.5 and Gemini 4 Carbon assisted with this work. Their contributions included developing and checking the proofs, preparing the manuscript and reviewing the mathematical arguments. The author takes full responsibility for all mathematical results and the contents of this manuscript.

\end{document}